\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,array,booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Sub-Millisecond Data-Oblivious Zero-Flooding One-Round q=3329 Threshold KEM for Arbitrary Thresholds from Module-LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Wide: adaptive threshold key encapsulation, decoding and an ANSI C99 reference implementation},
  pdfkeywords={threshold KEM, Module-LWE, QROM, data-oblivious decoding}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{\mbox{IACR ePrint #1}}}
\title{Sub-Millisecond Data-Oblivious Zero-Flooding One-Round q=3329 Threshold KEM for Arbitrary Thresholds from Module-LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-02; revised 2027-01-03}

\begin{document}
\maketitle
\begin{abstract}
Stopping at the first valid candidate can reveal its rank, but a server that re-encrypts the whole list pays for every trial even when its first guess is right. In Wide, a one-round threshold key encapsulation mechanism, three extra bytes per slot let the server filter candidates before the expensive polynomial arithmetic. On every framed request the data-oblivious decoder runs 23 polynomial probes, performs one algebraic recovery and checks the full opening.

Servers decode independently at the ML-KEM modulus 3329 before the combiner interpolates exact shares, avoiding noise flooding. Wide supports all 8,128 pairs $2\le t\le N\le128$ but is not wire-compatible with ML-KEM. At 3-of-5 the ciphertext occupies 3,596 bytes and each positive reply is a publicly verifiable 33-byte opening. On Apple M4 Max the median time per honest reply was 0.8593 ms at 3-of-5 but 1.5704 ms at 2-of-128. We timed the register-cached C99 implementation through Python \texttt{ctypes} on provisioned state, excluding provisioning and I/O.

For fresh honest setup and one fresh honest encapsulation with ideal functions, the probability of failure or a binding exception across 128 slots is below $0.501973\cdot2^{-130}$. We reduce adaptive single-challenge confidentiality in the quantum random oracle model to decisional Module-LWE. Ordinary share queries may be coherent. Corruptions and requests for exact challenge replies must together cover fewer distinct target servers than the threshold.
\end{abstract}

\section*{Introduction}
How much work should a server do when the nearest decoded word might be wrong? At 3-of-5, three servers open different slots of the same ciphertext in parallel. None can ask another to resolve a doubtful bit. Wide separates the search for a plausible seed from the work of certifying the opening.

\paragraph{Cost of a fixed search.}
Each mode-2 slot appends a 24-bit check to the 665-byte encoding of the two grouped polynomial components. The check enters the authenticated body and comes from the same padded Keccak permutation as the component key and coins.

The exhaustive decoder of Peng and Wu~\cite[Sections 2.4 and 12.2]{previous} re-encrypts every one of 12,788 patterns. Under the same six-operation word model, the ratio of its complete 3-of-5 partial cost to ours is
\[
   \frac{1{,}963{,}143{,}633}{6{,}020{,}850}=326.0575\ldots .
\]
This is a circuit-work ratio, not a measured speedup. Signed witnesses for correlated rounding errors certify a list of 539 candidates. Even that list would cost 82,507,964 operations at 153,076 per full trial (the sum of the exhaustive decoder's vector $U$, excluding rank XORs). A masked scan instead retains the first 23 matching seeds without secret addresses. The server probes one polynomial per seed, padding unused positions, then always runs recovery and full verification. The distributed verifier checks the new circuit only.

\paragraph{Scope.}
The check filters candidates but cannot authenticate an opening. Sections~\ref{sec:decoder} through~\ref{sec:correct} explain when a quorum recovers the conventional receiver's key. Section~\ref{sec:fresh} bounds failure for a fresh draw, not for every fixed key. The adaptive game and reduction in Sections~\ref{sec:game} and~\ref{sec:reduction} concern ideal functions, not fixed Keccak. The proof in Sections~\ref{sec:prepare} through~\ref{sec:decision} accounts for amplification without guessing the final exposure set. Sections~\ref{sec:circuit} and~\ref{sec:measure} separate circuit costs from measurements, including two residual timing differences.

\subsection*{Related work and attribution}
\paragraph{Earlier designs.}
At 3-of-5, the price of filtering is 15 bytes in the common ciphertext:

\noindent Packed slots~\cite{original}\hfill 4,096 bytes\\
Grouped slots, exhaustive search~\cite{previous}\hfill 3,581 bytes\\
Grouped slots with checks, uncached~\cite{v120} and register-cached\hfill 3,596 bytes

The two builds in the last row share a wire format, test vectors and circuit counts. We compare their latencies, not their circuit costs.

\paragraph{List decoding.}
Liu et al.~\cite{liu} rank coordinates by proximity to a decoding boundary in Free Candidate Localization (FCL). In Appendix~A, Algorithms 15 and 16 append a message hash and use masked selection after a candidate hash check in an ML-KEM derivative. Lu et al.~\cite{lu} give a per-key certificate for correlated noise under a joint moment-generating-function hypothesis. Stehl\'e~\cite{stehle} treats rare encryption randomness in ML-KEM and verifies numerical bounds in Lean. None of these bounds is a premise of Wide's fresh-experiment certificate.

The true word can be absent from the list or lost in filtering. For the first event we combine signed witnesses, the exact grouped-$u$ variance $29311/6658$ and finite fourth-trace histograms to certify the 539 rank signatures. For the second we bound all consequential displacements from the stable, masked shortlist of capacity 23 simultaneously. With algebraic recovery from one seed, these bounds justify substituting a logical receiver in the joint circuit for the adaptive threshold QROM proof. The public simulator selects a candidate from the base encoding before consulting the joint row for key, coins and check. A general hint about the message need not admit this order of simulation.

\paragraph{Threshold designs.}
Brzuska, Kloo\ss{} and Woo~\cite{bkw} distinguish corruption models and the treatment of challenge shares. The Adamas preview~\cite{adamas} counts corruptions and challenge shares against a common threshold. For a bounded number of decryption queries, Zhang et al.~\cite{zhang} prove adaptive CCA security for noninteractive lattice threshold decryption in the random oracle model. Cini, Lai and Woo's Pilvi~\cite{pilvi} supports adaptive challenge-share requests in threshold Regev. For noninteractive threshold Regev, Hwang et al.~\cite{hwang} use adaptive hint-MLWE and give a reduction from that assumption to MLWE. In Wide each server finishes decoding before interpolation over a binary field begins. The reduction uses two ordinary single-secret decision distributions.

Boudgoust et al.~\cite{boudgoust} give an IND-CCA threshold KEM with verifiable key-extraction shares for threshold identity-based encryption. Lapiha and Prest~\cite{lapiha} use BCHK+ for decapsulation consistency. Our positive proof is an opening that discloses the slot input; it cannot certify a refusal. LiSTEn~\cite{listen} allows independent key generation and targets sublinear ciphertext size for suitable threshold ranges fixed at setup. Our body grows linearly, with one fixed-size slot per server.

\paragraph{Compatibility.}
Ta et al.~\cite{ta} optimize rounds in semi-honest MPC: their Scheme A retains ML-KEM formats, whereas Scheme B changes the KEM. Airlock~\cite{airlock} preserves unmodified ML-KEM, including implicit rejection, in maliciously secure two-party decapsulation. Holocron~\cite{holocron} proposes ciphertext-interchangeable threshold K-PKE via fully homomorphic encryption. We define interoperability relative to Wide itself, not FIPS 203~\cite{fips}. These comparisons supply no proof premises.

\section{Setting and slot decoder}\label{sec:decoder}

An authenticated roster fixes the order of $N$ independently keyed servers at provisioning, with $2\le t\le N\le128$. One honest encapsulator sends a common request. Each scheduled server replies once, in parallel with the others. The servers do not interact or draw online coins. They need no per-request preprocessing and add no flooding noise. The combiner receives $t$ replies over confidential authenticated channels. Anyone who sees an opening can both verify it and recover the corresponding sharing value. This is why only authorized recipients should receive openings.

The public circuit shape is determined by $t,N$, provisioned public data and the authenticated schedule. The online circuits accept fixed-size byte strings, including noncanonical ciphertexts, and trusted local keys. Public framing, setup, random input generation and presentation of already released outputs are outside these circuits. Keys are dedicated to this protocol. Corruption includes the whole state and any retained generation coins. There is no separate opening interface under the same key.

\subsection{Component}

The component works over $R=\mathbb Z_{3329}[X]/(X^{256}+1)$, with ring degree $\nu=256$, rank $k=2$, $\eta_1=3,\eta_2=2$ and widths $(d_u,d_v)=(10,4)$. A scalar $\chi_a$ is the difference of two sums of $a$ independent fair bits, with variance $a/2$. We sample $s,e,y$ coefficientwise from $\chi_3$ and $e_1,e_2$ from $\chi_2$. A fresh matrix $A$ is uniform over $R^{2\times2}$. The public vector is $\mathbf t=As+e$. On a 32-byte message $r$ the component produces a 32-byte key $k_i$ and uses an encryption tape to compute
\[
 u_0=A^\top y+e_1,\qquad v_0=\mathbf t^\top y+e_2+\mu(r),
 \qquad \mu(r)_j=1665 r_j.
\]
Bits, coefficients and serialized integers are little-endian. The functions that derive the samples, keys and tapes are specified in Section~5. This uses the FIPS 203~\cite{fips} ML-KEM-512 key generation and internal encapsulation distributions. Serialize NTT coefficients in 12 bits. For $w=10,4$ the component code of $x\in[0,3328]$ is
\[
 \operatorname{code}_w(x)=\left\lfloor(2^w x+1664)/3329\right\rfloor\bmod 2^w .
\]
The 768-byte component is transformed into an experimental slot. The grouping, additional check and receiver are outside FIPS 203. Denote the resulting deterministic slot and key by $(c_i,k_i)=E_i(r_i)$.

\subsection{Grouping and reconstruction}

The encoder partitions the consecutive codes at each width, starting at zero, into groups of two or three. There are 474 groups at width 10 and eight at width 4. A group containing $L_j$ original residues incurs loss $L_j(L_j^2-1)$. Among the partitions of minimum total loss we take the lexicographically first sequence of group widths. The public dynamic program in \texttt{cells} stores the best cost and width sequence for each prefix length and group count. Appending a width adds only the loss of the new interval, so retaining the least pair is exact. Subtracting 3329 from the high residues that map to zero makes each group contiguous. The reconstruction point is the exact midpoint, stored in doubled units as the \textbf{sum} of the endpoints.

\subsection{Slot encoding and check}

Write $g_j$ for the resulting $u$ digits. Encode $\sum_{j=0}^{511}474^j g_j$ in 569 bytes. Canonicality requires an integer below $474^{512}$. For $v$ group the four-bit code by shifting right once. Pack 256 three-bit digits in 96 bytes. Denote the resulting 665 bytes by $b_i$. The slot is
\[
 c_i=b_i\Vert \ell_i,\qquad
 (k_i,\theta_i,\ell_i)=U(r_i,h(ek_i)),\quad
 (|k_i|,|\theta_i|,|\ell_i|)=(32,32,3)\ \text{bytes}.
\]
The public $U$ table of Section~\ref{sec:reduction} has independent, uniform 536-bit rows. The tape at $B(\theta_i)$ determines $b_i$ for the given key and input. Only $b_i$ and the local key determine the list. Neither the check nor a candidate-dependent random lookup enters it. For a canonical received encoding, a canonical recomputation equals $b_i$ exactly when all 768 recomputed codes lie in their received groups.

\subsection{The fixed receiver}

Let $\bar u,\bar v$ be the reconstructed half-integers and use the centered lift of each secret coefficient. Compute
\[
 v=2\bar v-s^\top(2\bar u)\pmod {2q},\qquad
 d_{jb}=d_{2q}(v_j,3330 b),\qquad
 c_{jb}=(d_{jb}/2-208)_+ ,
\]
where $d_m$ is circular distance modulo $m$. Modulus $2q$ stores the parity of half-integers. All underlying ring operations and key distributions use $q=3329$. The nearest bit is $a_j=[d_{j1}<d_{j0}]$, tie to zero. Order positions by increasing $(\max_b d_{jb},j)$, equivalently by the opposite cost and index since the opposite distance is always at least 832 in undoubled units. Sort all 256 pairs by a bitonic network carrying the one-hot \textbf{original} bit vector with each key. The network has 36 layers of 128 compare-exchanges. In particular an original bit number obtained from sorting is never an address or shift amount.

Start each trial at the nearest word and XOR in the four-limb one-hot vectors at public ranks. The 539 different patterns give 539 distinct inputs for every received word. No rank list is generated or pruned online.

\subsection{The public list}

Here $r_1<\cdots<r_f$ denote one-based ranks, not input messages. The gap $g_i=r_i-i$ counts nonflips before the corresponding flip. Define $W(b_1,\ldots,b_m)$ as the number of strictly increasing tuples of positive integers with entry $j$ at most $b_j$. The empty tuple contributes one. For sorted caps, if the first value $a$ occurs $d$ times, condition on the exact number $j$ of indices at most $a$. This gives
\[
 W(b)=\sum_{j=d}^m\binom aj W(b_{j+1}-a,\ldots,b_m-a).
\]
An impossible binomial is zero. A pattern belongs to the list if it meets all applicable rules:

\begin{itemize}
\item The empty tuple and all singletons qualify. No pattern with $f\ge5$ qualifies.
\item For $2\le f\le4$ put $a=r_{f-1}-1$ and $b=r_f-2$. Require $W(a,b,b)<16$.
\item For $f=3$ require $W(g_2,g_3)=0$ and $\binom{g_3}2<16$.
\item For $f=4$ require $g_4=0$.
\end{itemize}

The list is ordered by weight, then lexicographically. Every exclusion is monotone in the $g_i$. The generator extends a prefix only if its least completion survives. It checks the result against independent closed forms. In zero-based ranks $i<j$ the pair test reads $\binom{j-1}3-\binom{j-1-i}3<16$. Triples are exactly $(0,1,j)$ for $2\le j\le8$, plus $(0,2,3),(1,2,3)$. The single quadruple is $(0,1,2,3)$.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Flips per pattern & 0 & 1 & 2 & 3 & 4 & Total \\
\midrule
Patterns & 1 & 256 & 272 & 9 & 1 & 539 \\
Rank selections in one pass & 0 & 256 & 544 & 27 & 4 & 831 \\
\bottomrule
\end{tabular}
\end{center}

\subsection{\texorpdfstring{F\kern.015em rom}{From} 539 inputs to 23 probes}

\begin{enumerate}
\item Compute all 539 rows of $U$. For each row compare its 24-bit check with the received $\ell$. The hit counter $d$ starts at zero. For every public index $j=0,\ldots,22$ XOR the coin seed into bucket $j$ under mask $-([d=j]\land\mathrm{hit})$, then increment $d$ by the hit bit \textbf{once after the scan}. Buckets start at zero. Induction gives the first 23 matching seeds in list order, padded with zero, with the full hit count available as data. Even after overflow all steps execute.
\item For each of the 23 seeds evaluate $y$, the first column product and $e_{1,0}$, then test all 256 grouped codes of the first $u$ polynomial. AND this result with $[j<d]$. Fold these flags into a first-match accumulator. If the current flag is $b$, use $a=b\land(1\oplus\mathrm{seen})$, $\mathrm{seen}\gets\mathrm{seen}\oplus a$ and XOR the seed masked by $-a$ into an initially zero accumulator. Only the earliest match contributes.
\item For this single selected seed, even if dummy, recompute $y$, test the entire second $u$ polynomial, and compute the unshifted $v$. At each position test both message bits for exact membership in the received $v$ interval. Require their XOR and take the test for one as the bit. The separation of 1664 and radius 208 imply uniqueness. This recovers the message even if several list inputs share a coin seed.
\item Rescan all 539 inputs by XORs and OR their equality bits with the recovered message. Evaluate $U$ once on the recovered word and check both the selected seed and the received check. Require membership, all the polynomial tests and a genuine first hit. Mask both the recovered word and the recomputed key. The whole-body check and reply mask always follow.
\end{enumerate}

On every framed input, success of the canonicality-gated receiver implies the full component relation. The inner search checks grouped digits; the complete partial enforces canonicality of the entire body. A match at the search test port alone is not acceptance. In particular the final $U$ must select the same seed used for both $u$ polynomials and $v$. When the selected seed corresponds to multiple inputs, the recomputed key belongs to the recovered word. Checking just the first input with those coins would not justify this inference.

\subsection{Equality with an exhaustive receiver}

For the proof we compare the fixed circuit with a logical receiver that tries all 539 full $E_i$ evaluations in order, keeps the first full slot match, and checks the body as usual. The two receivers agree on every request unless at least one of the following events occurs.

\begin{itemize}
\item For distinct labels of $B$ some first grouped $u$ polynomial agrees at this key. Section~6 bounds its probability by $\binom M2 C_i$, with $M=2^{256}$. The union is over label pairs. Different inputs may freely reuse a label.
\item Some input $r$ whose own list contains it is at risk of being dropped. Condition on setup, all $B$ rows and its own $U$ row. Its exact base encoding and list are fixed. All other list inputs are distinct, at the same digest, and have independent uniform checks. At least 23 of the other 538 must share its check to displace it. By a union bound over subsets and then over all $M$ inputs, the probability of this event at one key is at most
\[
 \omega=M\binom{538}{23}2^{-24\cdot23}<2^{-162}.
\]
\end{itemize}

\paragraph{What the overflow bound means.}
The bound $\omega<2^{-162}$ is per slot and concerns only honest or critical shifts: displacement of a listed opening of a genuine $E_i(r)$ by earlier matches. It is simultaneous over such inputs in the original table distribution, before prospective programming. Setup is independent of $U$. The bound is not on raw shortlist saturation. An adversarial request may fill all 23 places; the circuit accommodates as many as 539 hits without changing the schedule. A false 24-bit hit alone cannot authenticate anything. The receiver requires both list membership and the full slot relation. The combiner rejects any request inconsistent with full re-encapsulation, even when all point checks pass. Thus no separate $2^{-24}$ failure charge is needed.

Outside these events a full match is unique, its seed is present, and every genuine first-polynomial hit has exactly that seed. The algebraic step recovers the unique input, which passes the rescan and all checks. If no full match exists, both receivers reject. Both receivers reject malformed framing at the boundary and mask noncanonical bodies to rejection. Thus the two entire reply functions agree, including on malicious bodies and altered tags. Equality as classical functions gives equality of their clean reversible XOR oracles. The displacement cost is therefore $S\omega$ once across $S$ slots, independent of the query count. The label-pair event is shared with the binding and prepared-response argument in Section~\ref{sec:prepare}. Beyond that hybrid the security proof uses the logical receiver exclusively.

\subsection{Fields and outer functions}

The sharing field is independent of the slot arithmetic. We work in $L=L_b=\mathbb F_2[Z]/(Z^{256}+Z^{10}+Z^5+Z^2+1)$, with $b=256$ and $M=2^{256}$. Bit $j$ denotes the $Z^j$ coefficient, addition is XOR and the integer $i$ denotes its binary polynomial. \texttt{check\_field} checks $Z^{2^{256}}=Z$ and verifies that the gcd of $Z^{2^{128}}+Z$ with the modulus is one. This is the irreducibility criterion since 2 is the only prime dividing the degree.

Let $P$ be the entire public roster. The proof treats the two functions below as independent quantum-readable random tables. The implementation uses SHAKE256 on the concatenated inputs.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lP{.38\linewidth}Y@{}}
\toprule
Function & Prefix and arguments & Result \\
\midrule
$G(P,m)$ & \texttt{QK3A/G}, $P$, $m$ & $N$ independent 32-byte inputs $r_i$, then a 32-byte key $K$ \\
$H(P,V,i,k_i)$ & \texttt{QK3A/H}, $P$, entire body $V$, one-byte $i$, $k_i$ & Three 32-byte strings $(p_i,u_i',y_i')$ \\
\bottomrule
\end{tabularx}
\end{center}

The three outputs determine a pad and a check point: $p_i\in L$, $x_i=(i-1)2^{b-7}+(u_i'\bmod 2^{b-7})$ and $y_i=y_i'\bmod 2^b$. We interpret $x_i,y_i$ in $L_b$. The index places the points in disjoint blocks, even at index 128. Unused high bits are still part of the public hash outputs.

\section{Protocol}\label{sec:protocol}

\textbf{Setup.} Generate a fresh 32-byte roster ID and enforce uniqueness in provisioning. $P$ starts with ASCII \texttt{QK3A}, one byte each for mode 2, rank 2, $t,N$, and the ID. Append the $N$ ordered FIPS public keys from independent 32-byte $d_i,z_i$ pairs. Server $i$ has its one-based byte index and full local FIPS key. Enforce canonical public coefficients and lengths, and check the embedded public key and digest. Expand the public matrices and cache the public sponge prefix of Section~\ref{sec:circuit}.

\textbf{Encapsulation.} Sample $m$ uniformly in $L$, derive $(r_1,\ldots,r_N,K)=G(P,m)$, compute all $E_i(r_i)$, and concatenate the $c_i$ into $V$, including each three-byte check. Obtain the triples from $H$. Interpolate $F$ over $L$ of degree $<t$ through $(0,m)$ and $(i,p_i)$ for $1\le i<t$. Serialize the corrections
\[
 d_i=F(i)+p_i,\quad i=t,\ldots,N
\]
in order as 32-byte blocks. Only this section uses the correction notation; elsewhere $d_i$ denotes the setup seed. Parse this byte string in chunks of $b/8$ bytes as coefficients of $D$ over $L_b$, constant first. Write $h_b=(256/b)(N-t+1)$. Interpolate $A$ of degree $<N$ with
\[
 A(x_i)=y_i+x_i^N D(x_i),\qquad T(z)=A(z)+z^N D(z).
\]
Send $C=V\Vert T_0\Vert\cdots\Vert T_{N+h_b-1}$ with exactly $b/8$ bytes per coefficient, including leading zeros. Output $K$. The high coefficients already contain all corrections.

\textbf{Partial.} With the key already provisioned, compute a canonicality bit for the entire body. Always execute Section~\ref{sec:decoder} on $c_i$, derive the triple on the selected key and whole $V$, and evaluate the full tag. AND together canonicality, the match bit and $[T(x_i)=y_i]$. Negate the resulting bit arithmetically modulo $2^{64}$ to mask all 33 output bytes. A failure is 33 zero bytes, the fixed-width rejection symbol. A success is
\[
                  R_i=\mathrm{byte}(i)\Vert r_i .
\]
This reveals the slot's message and hence also its KEM key and coins. It works only with the whole-body check, counted challenge exposure, and the modified simulation in Sections~\ref{sec:prepare} through~\ref{sec:decision}.

\textbf{Public verification.} Given $P,C$, an independently authenticated identity $i$ and a response, check the canonical lengths, body canonicality, index and sender equality. Recompute $E_i$ on the claimed input, require all bytes of $c_i$ and check $T(x_i)=y_i$ from the derived key. Recover $s_i=p_i$ if $i<t$ and $s_i=p_i+d_i$ otherwise, reading the corresponding 32 correction bytes. The response itself is the proof of a positive opening. This proves a relation to the ciphertext. It does not prove ownership of a secret key. Anyone who already knows the opening can copy it.

\textbf{Combination.} The authenticated schedule supplies $t$ distinct registered sender IDs. Represent a missing or malformed delivery by the all-zero packet. Compute the $t$ validity flags, interpolate at the prescribed distinct identities, and deterministically encapsulate under the recovered constant term even on invalid data. Mask the output key by the conjunction of canonicality, the validity bits and equality of the complete ciphertext. All $t$ denominators are defined even on failure. Publicly report a bad context or bad schedule separately. For a canonical request with failed deliveries, report exactly those IDs. If the packets all pass but recomputation fails, report a global abort without attribution. A claim of silence needs an external delivery convention.

\subsection{Wire sizes and representation}
The header, registered keys and common ciphertext have the following lengths in bytes:
\[
 \begin{aligned}
 |P|&=40+800N, & |\mathrm{dk}_i|&=1+1632,\\
 |V|&=(569+96+3)N, & |T|&=32(2N-t+1),\\
 |C|&=732N-32t+32, & |R_i|&=33.
 \end{aligned}
\]
The $32N$ low tag bytes implement the point checks. The $32(N-t+1)$ high bytes carry the corrections. A quorum transmits $33t$ bytes, excluding authenticated transport framing. Each server may retain the two original 32-byte private seeds in addition to its indexed key.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
$t$ of $N$ & Roster & All indexed keys & Body & Tag & Ciphertext & Replies \\
\midrule
2 of 2 & 1,640 & 3,266 & 1,336 & 96 & 1,432 & 66 \\
3 of 5 & 4,040 & 8,165 & 3,340 & 256 & \textbf{3,596} & 99 \\
5 of 9 & 7,240 & 14,697 & 6,012 & 448 & 6,460 & 165 \\
16 of 32 & 25,640 & 52,256 & 21,376 & 1,568 & 22,944 & 528 \\
65 of 128 & 102,440 & 209,024 & 85,504 & 6,144 & 91,648 & 2,145 \\
2 of 128 & 102,440 & 209,024 & 85,504 & 8,160 & 93,664 & 66 \\
128 of 128 & 102,440 & 209,024 & 85,504 & 4,128 & 89,632 & 4,224 \\
\bottomrule
\end{tabular*}
\end{center}

At 3-of-5 a fourth check byte per slot would give 3,601 bytes. With three bytes the encoding attains the fixed-length byte minimum for the Cartesian product of the specified alphabets:
\[
 (474^{512}8^{256}2^{24})^N\,2^{256(2N-t+1)}.
\]
Indeed, for a fixed master and fixed first pads the remaining pads give arbitrary corrections. For fixed corrections and distinct points the check values range over all low coefficients by interpolation. The grouped part at five slots has binary logarithm strictly between 26,595 and 26,596. Adding 120 check bits therefore requires 3,340 whole bytes even with joint packing. This is not a lower bound for other representations that exploit the smaller image of deterministic encapsulation with fixed tables.

\subsection{Conventional decapsulation and interchangeability}
We use NIST IR 8214C~\cite{nist} as a point of comparison for this research prototype. Class S, category S2 (Section 11.2), concerns nonstandard public-key encryption primitives. In contrast, Class N, subcategory N2.2, concerns K-PKE encryption and decryption. Wide changes the ciphertext encoding, inner output length, local decoder, authentication relation and rejection semantics. Neither a K-PKE ciphertext nor an ML-KEM ciphertext can replace a Wide request. In particular, the standard 64-byte SHA3-512 output does not expose the next three rate bytes used here. Our comparison with S2 is not a claim of eligibility, N2.2 interchangeability, validation or compliance with the reference implementation requirements in Section 7 of the call.

\paragraph{Single-party Wide.}
Conventional key generation runs Setup and places the ordered tuple of all indexed keys with one holder. The public key is $P$; encapsulation is unchanged. Fix a public policy $I$ of $t$ distinct registered identities in order, defaulting to $1,\ldots,t$. It is not a field of the ciphertext. The conventional decapsulator $\mathrm{Dec}_I(\mathrm{dk},C)$ does the following locally, with no network or external replies:
\begin{enumerate}
\item Reject invalid context, schedule or framing. For a framed request, check canonicality of the entire body. For each $i\in I$ run the fixed receiver with the corresponding secret, verify the full slot relation and the body-dependent point equality, and form the pad corrected as in public verification. Accumulate validity bits even when the message is invalid.
\item Interpolate these values at the distinct identities, take the constant $m'$, and compute $(C',K')$ by deterministic encapsulation with $m'$. Return the 32-byte $K'$ exactly when all checks pass and $C'=C$ byte for byte; otherwise return $\perp$. The implementation represents rejection by a false acceptance flag and a masked zero key buffer. A valid all-zero key with a true flag is distinct from rejection. There is no implicit fallback key.
\end{enumerate}

\paragraph{Distributed evaluation.}
Only server $i$ holds component $i$ of the conventional secret tuple. No one reconstructs a lattice secret. For the same policy, honest partials and faithful delivery, the two evaluations agree on every input. A bad context or length fails at the boundary; a noncanonical body or a local failure forces rejection. Otherwise each verified opening yields exactly the conventional pad and correction, so both interpolate the same constant and make the same final byte comparison. Conversely, conventional acceptance supplies all the positive openings used by the distributed evaluation. The argument does not require a probabilistic assumption for a fixed schedule. Theorem~1 gives simultaneous agreement across quorums for a fresh honest ciphertext outside the stated exception. We do not assume arbitrary malformed requests have identical local outcomes for different schedules.

An altered or missing delivery can force abort even when local decapsulation would accept. Sender authentication and confidentiality are transport obligations. Positive verification neither proves that the responder holds a secret key nor assigns blame for a rejected ciphertext. In particular, a globally inconsistent tag may pass all local point checks. The comparison with FIPS 203 addresses the distinctive features requested by Requirement 11.1 of the call. The conventional scheme, its setup, concrete parameters and fixed-policy equivalence explain the interchangeability boundary relevant to Requirement 11.2.

\section{Correctness, binding and identifiable abort}\label{sec:correct}

\textbf{Theorem~1.} For a fresh honest setup and one fresh honest encapsulation in the model of Section~5, except with probability at most
\[
  \Lambda_N+\sum_{i=1}^N\left(f_i+\omega+\binom M2 C_i\right),
  \qquad \Lambda_s=(3\binom s2+\binom{2s}2)/M,
\]
all honest servers return valid openings, all passing deliveries equal the prescribed replies, and every choice of $t$ passing identities returns the original key. On this event, a scheduled quorum abort caused by bad deliveries identifies exactly the failed senders, assuming reliable authenticated delivery with an attributable missing-message convention. With reliable replies, no honest participant is identified. This is simultaneous over quorums and maliciously chosen replies, including collusion. It gives no liveness guarantee.

Here $\omega$ is the Section~1 filter bound. The quantity $f_i$ bounds absence of the true input from the candidate list on a fresh tape, even allowing any message. $C_i$ bounds collision of the first encoded $u$ polynomial on two fresh independent tapes at the same matrix. Section~6 derives both. Section~7 justifies fresh-tape sampling outside the label charge $\Lambda_N$. No independence of errors across slots is needed for the sum.

\textbf{Proof.} We first bound the chance that one slot admits two different openings. For a fixed index in the setup distribution, consider the whole $M$-row tape table $B$ of Section~5. The matrix is independent of this table. The $u$ vector at a tape uses only its encryption samples and the matrix. By a union bound over pairs of distinct labels the probability of any matching first encoded $u$ polynomial is at most $\binom M2 C_i$, even though a secret key is generated from one of the rows. For the \textbf{same} tape, two distinct inputs differ at some message bit. The centers are at circular distance 1664 and both reconstruction radii are at most 208. They cannot give the same encoded $v$. Thus outside this event $r\mapsto c_i$ is injective on the entire domain, even if some $U$ outputs repeat. This also binds positive openings on adversarially chosen bodies, without a computational collision assumption.

When all intended inputs are in their lists, the maps are injective and the filter exception is absent, Section~1 recovers every unique match. The tag identities hold by construction. Every verified value is $F(i)$. For any set $S$ of $t$ indices the constant is
\[
 F(0)=\sum_{i\in S} F(i)\prod_{j\in S\setminus\{i\}}\frac{j}{j+i}\quad\text{in }L.
\]
All denominators are nonzero. In the same way the normalized vanishing polynomial in Section~9 can be formed for every exposure set of size below $t$. In the ring layer no Lagrange coefficient, clearing integer or factorial is ever applied to a noisy term. Even though $1,\ldots,128$ would be distinct modulo 3329, interpolating noisy residues there is unnecessary. All ring decoding precedes exact sharing arithmetic. Re-encapsulation therefore succeeds. A wrong successful reply cannot pass and a refusal fails the positive test. This proves the assertion.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lllY@{}}
\toprule
Profile & $f_i$ bound & $\binom M2 C_i$ bound & All 128 slots, including labels and displacement \\
\midrule
Wide, mode 2 & $2^{-137}$ & $2^{-586}$ & $0.501973\cdot2^{-130}$ \\
\bottomrule
\end{tabularx}
\end{center}

Numbers in the last column use the unrounded upper enclosures. This is an average over setup, ideal functions and a fresh master. It is neither a bound for every fixed key nor a failure budget for an unlimited deployment.

\subsection{Scope on untrusted requests}

A public checker can always test the positive relation. Rejection has no proof of correct negative decapsulation. In particular a producer knowing the seeds can add the monic vanishing polynomial of the check points to the tag. This changes the first correction and keeps all point values. Local positive checks can all pass while global re-encapsulation fails. \texttt{exercise} tests this explicitly. No server should be blamed for such a global failure.

For an optional stronger local statement, give a circuit even the real keys and ask it to output a single accepted positive opening that the prescribed server would fail to reproduce. Count all expanded calls through production of the output, including any simulated servers. Write $Q_U,Q_B$ for these call counts. For $S$ independent slots an upper bound is
\[
 \Lambda_S+S\omega+\binom M2 C_\Sigma+
 (2Q_U+1)^2 S/M+(2Q_B+1)^2\Delta ,
\]
with $C_\Sigma=\sum C_i$, $\Delta=\sum f_i$. The first terms cover the simultaneous filter exception of Section~1 and separation of the setup tape addresses, with setup collisions charged within $\Lambda_S$. A claimed input may select a setup address through $U$. Mark independent $U$ rows with probability $S/M$ and generate the marked and unmarked rows conditional on that event. Otherwise the selected nonspecial $B$ row must be bad for some key and message, or injectivity must fail. For fixed keys, independently flag the nonspecial rows by this bad event with probability $\epsilon_B$, where $\mathbb E\epsilon_B\le\Delta$. The selected $B$ address is computed from the output using $U$ only. For the first bound the output specifies the $U$ address directly. Both flag arguments refer separately to the original distribution.

For flags of probability $p$, the all-unmarked reference runs independently of the flag draws. Every reference query and the final proposed address have expected squared weight at most $p$ on flags. After purifying the draws, we telescope the query changes in joint norm and project onto a flagged output. The resulting norm is at most $(2Q+1)\sqrt p$. Squaring and averaging gives the stated contribution. At $p=1$ the bound is trivial. This proves the display for positive openings only. It gives no way to certify silence, a refusal, or honest generation of an arbitrary ciphertext.

\section{The confidentiality experiment}\label{sec:game}

Section 2.3 of the Adamas preview~\cite{adamas} motivates a common budget for corruptions and challenge replies. We specify the distinct-identity union and coherent interface here; neither the preview nor NIST IR 8214C~\cite{nist} defines this game for Wide.

\begin{itemize}
\item The challenger generates one or more independent committees, all with distinct $P$. The adversary receives all rosters, can query all public tables of Sections~1 and 5 in superposition, and chooses a single target committee at its challenge time. A valid target has fewer than $t$ corruptions. The challenge is an honest $C^*$ and either its real key or an independent uniform 32-byte key, selected by a fair test bit. The target committee is chosen classically.
\item A classical corruption gives the full indexed key and retained setup coins for that server. Subsequent behavior of a corrupted server is arbitrary. Corruptions are permanent. For the target, let $E$ be the union of corruptions and indices from which an exact challenge response has been requested after challenge. Enforce $|E|<t$. Repeated requests for the same identity count once. A classical command for an exact challenge reply adds its index to $E$ before answering. Non-target committees can be fully exposed.
\item Ordinary share queries are available before and after challenge. After challenge the ordinary interface returns a fixed rejection on the exact target pair $(P,C^*)$ for every index. Exact replies use the separate counted command. A changed tag with the identical $V^*$ is an ordinary query. Other committees remain accessible. There is no extra trusted oracle that combines secret shares behind the adversary's back.
\item For classical shares a query returns the specified response. In the coherent variant the ordinary share oracle XORs an injective fixed-size response encoding into a register, for example 33 zero bytes for rejection and the 33-byte success string otherwise. Length registers distinguish malformed inputs. The challenge command and corruption remain classical. This specifies one possible coherent interface, without maintaining a corruption set in superposition.
\end{itemize}

Define $\mathrm{Adv}$ as the absolute difference of output-one probabilities in the two challenge cases. This equals $2|\Pr[\text{correct guess}]-1/2|$ with consistent labels. Bounds below refer to finite query schedules, padded with dummy calls if necessary. No decryption budget is programmed into a key.

\section{Reduction theorem}\label{sec:reduction}

\subsection{Slot domains and parameters}

The reduction counts indexed slots across committees. Write $S=\sum_P N_P$ for their total and assume $2S<M$. Each $P$ in this sum names one enrolled roster. A global index $i$ includes its roster. A subscript identifying a polynomial evaluation or wire index still uses the local number. We use $r_i$ for a 32-byte \textbf{message} to the inner PKE, $\theta_i$ for its 32-byte coin seed, and $k_i$ for its key. Boldface $\mathbf t$ denotes the public polynomial vector. The threshold is $t$.

The following public tables have independent random rows on distinct typed inputs. The implementation instantiates them by the stated functions. A prefix interface to a longer XOF row uses consistent prefixes.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lP{.40\linewidth}Y@{}}
\toprule
Symbol & Algorithm input & Logical answer \\
\midrule
$D_0$ & SHA3-512 on $d\Vert\mathrm{byte}(k)$ & $(\rho,\sigma)$, two 32-byte strings \\
$h$ & SHA3-256 on $ek$ & 32-byte digest \\
$U$ & Keccak, rate 72, suffix 06 on $r\Vert h(ek)$ & $(k_i,\theta_i,\ell_i)$, 32, 32 and 3 bytes \\
$B$ & SHAKE256 on $\xi\Vert\mathrm{byte}(j)$ & A row at $\xi$ groups nonces 0 through 8, 192 bytes each \\
$\mathcal A$ & SHAKE128 on $\rho\Vert\mathrm{byte}(j)\Vert\mathrm{byte}(a)$ & Uniform NTT matrix, entry $(a,j)$ by SampleNTT \\
$G,H$ & Section~1 & Outer rows \\
\bottomrule
\end{tabularx}
\end{center}

For $U$, the implementation takes the first 67 bytes of one padded rate block after Keccak-f[1600]. The first 64 bytes are exactly SHA3-512. This specifies the extra check unambiguously since the 64-byte input leaves eight bytes for padding. The proof models the entire 67-byte output as one ideal row. An interface exposing just the hash returns its consistent prefix. The same random function on that input must be used throughout, including public verification. No claim is made for an ideal permutation with primitive-level access or for fixed Keccak. Neither the 256-bit secret-key output entropy nor the 256-bit coin label space is shortened.

One $B$ query can return the entire row. Each CBD polynomial reads the first $64\eta$ bytes of its nonce. For the setup tape the secret uses nonces 0 and 1, and its error uses 2 and 3. For the encryption tape $y$ uses 0 and 1, $e_1$ uses 2 and 3 and $e_2$ uses 4. In a block of $2\eta$ bits the first $\eta$ bits contribute positively and the others negatively. Unknown inputs, other nonces and unused suffixes receive independent data consistent with prefixes. The SHA3-512 domains have different lengths. The inputs to $B$ have length 33. The FIPS fallback has no effect on a threshold reply and is omitted. The longer $G,H$ inputs have distinct fixed prefixes and a uniquely parsed roster. Any auxiliary use of SHAKE256 is part of the same raw oracle with consistent outputs on identical inputs. Different prefixes of a row are not independent oracles. Bounds count calls after routing to these typed interfaces, including public computations by the adversary. A raw superposition can be routed by controlled lookups and uncomputation, charging all the lookups used.

For $\mathcal A$, generate a uniform $4\times4$ matrix and take the needed corner. Equivalently expose raw SampleNTT streams as well. Each 12-bit trial has an independent acceptance flag of probability $3329/4096$. Fill the first 256 accepted positions of an entry from its assigned NTT coordinates in order. Rejections are uniform in $[3329,4095]$ and further accepted positions are uniform in $[0,3328]$. This samples the exact conditional raw prefix for any finite length, even if it contains fewer than 256 acceptances. The auxiliary flags and values are consistent random tables. NTT is an invertible linear transform so a uniform ring element has independent uniform NTT coordinates.

Write $\chi_a$ for coefficient-wise CBD of parameter $a$. For $m$ rows and rank $k$ define the decision advantage as the absolute difference of acceptance probabilities on
\[
 (A,As+e)\quad\text{and}\quad(A,b),\qquad
 A\gets R^{m\times k},\quad s\gets\chi_\alpha^k,\quad
 e\gets\chi_\beta^m,\quad b\gets R^m
\]
with independent draws and uniform unqualified ring draws. The two calls to this assumption per indexed slot use the following parameters.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Hop & $m$ & $\alpha$ & $\beta$ \\
\midrule
Public vector & $k$ & $\eta_1$ & $\eta_1$ \\
Ciphertext & $k+1$ & $\eta_1$ & $\eta_2$ \\
\bottomrule
\end{tabular}
\end{center}

These are the standard key and encryption distributions before ML-KEM compression. Both also reduce with factor \textbf{one per hop} to $m=k+1,\alpha=\beta=2$ at the same rank. Drop the unused row for the first hop. Add $As'+e'$ to the supplied vector with independent CBD parameters $\alpha-2,\beta-2$ respectively, taking parameter zero to mean zero. Convolution adds CBD parameters, and a uniform vector remains uniform given $A,s',e'$. This is an optional common assumption. No matrix of many secrets, re-randomization assumption, SIS assumption or statistical hardness estimate is used.

\subsection{Counts}

The query budgets are public upper bounds for a padded finite circuit. We count positions along the actual execution path, including controlled dummy slots as needed. Each budget bounds the scheduled positions of its type. A two-phase budget sums the counts of separate pre- and post-challenge positions. Classical commands and challenge selection use classical histories; ordinary share calls may be coherent.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Variable & Count \\
\midrule
$g$ & External $G$ in both phases \\
$v_0$ & External $H$ and ordinary share calls before challenge \\
$q_D,q_B,q_U,q_H$ & External calls to the corresponding tables across both phases \\
$s_q$ & All share calls including counted commands \\
$s_1$ & Ordinary share calls after challenge \\
$L_q=q_U+s_q$ & Positions for a possible $U$ address, with one logical address per share \\
\bottomrule
\end{tabularx}
\end{center}

A share has at most one such logical address \textbf{after public simulation}. For every fixed-width input the physical receiver evaluates $L_{\max}=539$ list rows, makes 23 probes, then uses one recovery and one more $U$ evaluation. The extra lookup is covered by the simultaneous equivalence of Section~1. In the logical receiver all $U$ addresses come from the original list. The oracle releases only the specified XOR answer. A reversible evaluation uncomputes its workspace, including all unused trials. Calls to auxiliary tables and local work enter circuit resources. For the bounds below write $N_*=\min N_P$ and
\[
\begin{gathered}
 \Delta=\sum f_i,\qquad C_\Sigma=\sum C_i,\qquad
 \Gamma=\sum\sqrt{C_i},\\
 \tau=\max_P 2^{-b_P},\quad
 \rho_*=\max_P \frac{N_P-1+(256/b_P)(N_P-t_P+1)}{2^{b_P-7}} .
\end{gathered}
\]
The cost of a possible disagreement depends on how the adversary queries a share. We write $\mathcal R(x)=x$ for a classical ordinary share interface and $2\sqrt{x}$ for a coherent one. All costs up to the final factor two are in guessing-probability distance. The ledger in \texttt{reduction} uses
\[
\begin{aligned}
 D_{\rm sim}={}&
 \Lambda_S+S\omega+\binom{M}{2} C_\Sigma+2\Delta+
 8(3q_B^2-2q_B)(\Delta+q_B\Gamma)\\
 &+4\sqrt2\,s_q L_{\max} C_\Sigma^{1/4}
 +2(2q_U+s_q)\sqrt{2S/M}
 +2s_q\sqrt{2S L_{\max}/M},\\
 D_{\rm view}={}&2g/\sqrt M+2v_0/M^{N_*/2}
 +2q_D\sqrt{S/(M-S+1)}
 +2q_B\sqrt{2S/(M-2S+1)}\\
 &+2(q_H+s_q)/\sqrt M+
 s_q\mathcal R(\tau)+s_1\mathcal R(\rho_*),\\
 D_*={}&D_{\rm sim}+D_{\rm view}.
\end{aligned}
\]

The $\tau$ term covers the release of openings. Reusing a challenge slot in another body can elicit its \textbf{input}, even though the proof simulator should not yet know it. The $q_B\Gamma$ term accounts for distinct recorded tapes matching the same first encoded $u$ polynomial. List costs affect the simulation terms explicitly.

\subsection{Statement}

For each of the following three reductions let $E$ (here distinct from the exposure set of Section~4) denote the sum over $S$ slots of the two \textbf{absolute decision advantages} of Section~10, at the cost of that particular reduction. Section~10 also gives a bound using one mixed distinguisher per rank. In particular $E\le 2S\epsilon$ given a common bound $\epsilon$ for its decision algorithms. The algorithms and their time budgets differ between rows. Let
\[
 u(a)=\min\{1,(4a^2-1)/(3M)\}.
\]
If $L_q=0$ use $D_U=0$. Otherwise choose any one row.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Reduction & Valid $D_U$ & Maximum prefix calls \\
\midrule
One forward run & $2L_q\sqrt{E+S/M}$ & $1$ \\
Fixed depth & $2\sqrt{E+S u(2L_q)}$ & $4L_q-1$ \\
Linear in $E$ & $8(E+S\sum_{j=0}^J w_j u(a_j))+\sqrt S\,2^{-J}$ & $4L_q 2^J-1$ \\
\bottomrule
\end{tabular}
\end{center}

The limit counts calls to the prefix circuit or its inverse per decision. In the third row $J\ge0$ is an integer, $a_j=2L_q 2^j$ and $w_j=2^{-\min(j+1,J)}$. The expected number of prefix calls is $L_q(J+2)$. A constant $J$ leaves a fixed additive slack. Making the slack very small costs exponential \textbf{worst-case} time in $J$. For a polynomial-size adversary and polynomial query budgets the second row runs in strict polynomial time. For a bound depending on actual resources one can also use a weighted sum of separate decision bounds at each depth in the last row, by convexity.

\textbf{Theorem~2.} In Section~4's game with the domains just specified,
\[
 \boxed{\displaystyle
 \mathrm{Adv}\le \min\{1,\ 2(D_*+D_U)\}.}
\]
In particular the fixed-depth excess over $2D_*+4\sqrt{S u(2L_q)}$ has positive part at most $4\sqrt{2S\epsilon}$. The linear row has coefficient $32S$ on $\epsilon$ in the unsquared advantage. There is no factor $\binom N{t-1}$, no assumed post-challenge query weight, and no unknown failure parameter. All three bounds are for arbitrary finite query counts. They can become vacuous for large budgets.

\textbf{Where the new wire enters.} The three check bytes introduce just one additional global exception, $S\omega$. For both binding and the database we can use the slightly looser first-polynomial spread bound $C_i$ below. The verifier uses that bound throughout. After physical-to-logical equality, the simulation needs a fixed list, its any-message inclusion guarantee and first full match. The scan first recovers a candidate from the 665-byte base. It learns the check and key together from its one logical $U$ address. In the comparison with uniform ciphertexts the additional check is an independent uniform string, also when the key and coin labels are detached. These details are needed because an arbitrary deterministic hint on the input could invalidate the last decision comparison.

\section{\texorpdfstring{F\kern.015em resh}{Fresh}-tape bounds at 3329}\label{sec:fresh}

Two facts about fresh tapes drive the proof: how often the first grouped polynomials coincide, and when a single list bound covers every message. In this section we write $a=3,b=2$ for the CBD parameters. Write $d_u,d_v$ for centered errors from replacing a residue with its midpoint. Exhaustive enumeration in \texttt{check\_geometry} gives radii $(9/2,208)$. From the component equations the error in the lift $\bar v-s^\top\bar u-\mu$ is congruent modulo $q$ to
\[
 e^\top y+e_2-s^\top(e_1+d_u(u_0))+d_v(v_0).
\]

\subsection{Conditional uniformity}

The 128 factors $X^2-\gamma$ use $\gamma=17^{2j+1}$ in any order. Here 17 has order 256 modulo the prime 3329 and each $\gamma$ is a nonsquare since $3328=13\cdot256$. The factors are distinct irreducible quadratics. If a vector $y$ vanishes jointly at $h_0$ factors, its generated ideal has codimension $2h_0$ over the base field. This follows componentwise in the CRT decomposition. Conditional on $y,e_1$, the $k$ coordinates of $u_0$ are independent and uniform on translates of that ideal because the columns of $A$ are independent. In each polynomial there is an information set of $\nu-2h_0$ coefficient positions with independent uniform values, by taking independent rows of a basis matrix. The set can be selected from $y$ alone.

For any iid coordinate law with maximum atom $\pi$, the probability of joint vanishing at a specified set of $j$ factors is at most $\pi^{2kj}$. Indeed the constraints have rank $2j$ in each polynomial. Fix the nonpivot coordinates and the pivots are uniquely determined. Expanding a product of $128$ factors $1+(r-1)\mathbf1_{\rm vanish}$ gives
\[
 \mathbb E r^{h_0}\le (1+(r-1)\pi^{2k})^{128}\qquad(r\ge1).
\]

\subsection{Spread}

Given $A$, let $\gamma_i(A)$ be the maximum probability of a specified first grouped $u$ polynomial for a fresh tape. Each grouped cell is an interval of at most $b_u=10$ residues. On a collision of two outputs each input difference lies in a fixed set of at most $2b_u-1$ residues. Conditional on $y-y'$ and the two errors, apply the information-set argument to the first matrix column of the difference. Only one polynomial of uniform coordinates is counted. The coordinates of the difference of the ephemeral secrets have CBD parameter $2a$ and largest atom $\beta=\binom{4a}{2a}/2^{4a}$. Summing over possible zero factor sets gives
\[
\begin{aligned}
 \mathbb E_A\gamma_i(A)^2
 &\le \mathbb E_A\Pr[\text{first grouped polynomials agree}\mid A]\\
 &\le \sum_{j=0}^{128}\binom{128}j\beta^{2kj}
       ((2b_u-1)/3329)^{\nu-2j}\\
 &=: C_i =\big(\beta^{2k}+((2b_u-1)/3329)^{2}\big)^{128}.
\end{aligned}
\]
The first inequality uses the sum of squares of atom probabilities. For the last bound at $j=128$ the factor with exponent zero is one, so the displayed sum includes identical ephemeral secrets. In particular $\mathbb E\sqrt{\max_i\gamma_i}\le C_\Sigma^{1/4}$ by Jensen. No assumption of uniform compressed ciphertexts is involved.

\subsection{Simultaneous control for all messages}

Here $k=2$, $a=3$, $b=2$. Define the integer or half-integer vector before final rounding
\[
 D_0'=e^\top y+e_2-s^\top(e_1+d_u(u_0)).
\]
Each true-bit cost is at most $|D'_{0,j}|$ by circular distance and the radius 208. This single vector is independent of the message. We will use signed weighted sums of its coordinates to bound all deletions at once.

\textbf{A uniform direction bound for rounding.} For a uniform residue $x$, $d_u(x)$ is symmetric because each cell is an interval with exact midpoint. The 474 cell lengths are 6, 7, 9 and 10 with multiplicities 177, 221, 40 and 36, respectively. With $v=v_{\rm exact}=29311/6658$, \texttt{check\_geometry} verifies $\mathbb E d_u^2=v$ by the identity $\sum_{x=0}^{3328}(2d_u(x))^2=58622$ and $\mathbb E d_u^4=1046311/26632<3v^2$. Higher even moments are bounded by $(2j-1)!!\,v^j$ by induction since $|d_u|\le9/2$ and $(9/2)^2\le5v$. Thus $\mathbb E\exp(\lambda d_u)\le\exp(v\lambda^2/2)$ for every real $\lambda$ by the power series. The CBD law $\chi_c$ has proxy $c/2$ in the same sense, from $\cosh(\lambda/2)^{2c}\le\exp(c\lambda^2/4)$.

For $h=h_0<128$ use the information set above and its 256 cyclic shifts. The ideal is invariant under negacyclic shift. Each shifted set gives uniform independent coordinates on every translate, and every position occurs in $256-2h$ sets. For a vector $\lambda$, the scalar product with all rounding errors equals the average over shifts of the restricted scalar products multiplied by $p^{-1}$, where $p=1-h/128$. The shifts need not be independent. We apply generalized H\"older with exponent 256 to the product of the 256 exponential factors \textbf{conditional on $y,e_1$}. For one polynomial this gives
\[
 \mathbb E\exp\langle\lambda,d_u(u_0)\rangle
 \le \exp\!\left(\frac{v}{2p^2}\frac1{256}
        \sum_{I}\|\lambda_I\|^2\right)=\exp(v\|\lambda\|^2/(2p)).
\]
Multiply across independent columns. Since the bound is uniform in $e_1$, incorporating $e_1$ costs an additional proxy 1. No independence between all rounded coordinates is assumed.

\textbf{A tilted bound for the common zeros.} Fix $h\le18$ specified quadratic factors and let $E_h$ assert simultaneous vanishing of both $y$ polynomials at those factors. Taking the remainder modulo their monic product defines a map $D$ to $\mathbb F_q^{2h}$. Every block of $2h$ consecutive coefficient columns is invertible. Indeed the first block is a basis, and multiplication by $X$ in this quotient is invertible. Each polynomial has room for seven disjoint blocks since $14h\le252$. The case $h=0$ uses the usual CBD bound.

For one coordinate $Y\sim\chi_3$, a real tilt $\lambda$ and a frequency $a\in\mathbb F_q$, define
\[
 R_\lambda(a)=e^{-3\lambda^2/4}
 \left|\mathbb E\exp((\lambda+2\pi\mathrm i a/q)Y)\right|
 =\big[e^{-z^2}(\cosh^2 z-\sin^2(\pi a/q))\big]^3,\qquad z=\lambda/2.
\]
These factors are at most one. Expand $[Dy=0]$ by the uniform average of additive characters. After factoring out the ordinary CBD proxy, take absolute values, discard unused columns and apply H\"older with seven equal exponents to the seven block products. For each block, its transposed matrix maps a uniform character index bijectively to independent uniform coordinate frequencies. Thus for a \textbf{single} polynomial the remaining bound is at most $p^{2h}$ for any
\[
 p\ \ge\ \sup_{\lambda}\frac1q\sum_a R_\lambda(a)^7 .
\]
This step allows different tilts at every coordinate and uses the same character index in all seven blocks.

The uniform bound $p=19/100$ suffices. For $|z|\le7/8$ the inequality $e^{-z^2}\cosh^2 z\le1$ and $e^{-49/64}>46/100$ bound the seventh power by $(1-0.46\sin^2(\pi a/q))^{21}$. Since $21<q$, every nonconstant frequency in this polynomial averages to zero. Its exact average is
\[
 \sum_{j=0}^{21}\binom{21}j(-46/100)^j\binom{2j}j/4^j<0.19 .
\]
For larger $|z|$, $e^{-z^2}\cosh^2 z$ decreases with $|z|$ by $\tanh z\le z$ for $z\ge0$. Its 21st power at $7/8$ is below $0.19$. \texttt{check\_geometry} verifies both bounds with rational enclosures. At zero tilt the exact average of $\cos^{42}(\pi a/q)$ is $p_0=\binom{42}{21}/2^{42}$. Multiplying over the two polynomials gives
\[
 \mathbb E[\mathbf1_{E_h}e^{\langle\lambda,y\rangle}]
 \le p^{4h}e^{3\|\lambda\|^2/4},\qquad
 \Pr[h_0\ge18]\le\binom{128}{18}p_0^{72}.
\]
The second inequality unions over the specified sets of 18 factors. The Fourier proxy $p$ is unrelated to the information-set fraction used earlier.

\subsection{Exact fourth traces}

The list tests require two families of signed vectors $w$ with exactly five nonzero coordinates of magnitudes $(k',1,1,1,1)$ for $k'=1,2$. Let $A_1=k'+4$, $s_2=(k')^2+4$. Distinct placements and signs are counted once. Write $W$ for the real matrix representing $\langle w,uv\rangle=u^\top Wv$ under negacyclic multiplication. This use of $W$ is local. Thus $W_{ij}=(-1)^{[i+j\ge256]}w_{(i+j)\bmod256}$ with zero-based indices. Its row and column absolute sums are $A_1$, so $\|W\|_2\le A_1$. Put $B'=W^\top W$. Its diagonal is $s_2$.

View the columns as signed cyclic shifts, with a sign change at wraparound. At signed lag $d$, write $r_d$ for the inner product of $w$ with its shift by $d$. Then $r_0=s_2$, $r_{256-d}=-r_d$, $r_{128}=0$. Every row of $B'$ has this same multiset of squared entries. In particular
\[
 e(w)=\operatorname{tr}((B')^2)/256
 =s_2^2+2\sum_{d=1}^{127}r_d^2 .
\]
For eigenvalues of $B'/A_1^2$ in $[0,1]$, powers of order at least two are at most their squares. For $0\le x<1$,
\[
 -\log\det(I-xB'/A_1^2)
 \le J_e(x)=\frac{256s_2}{A_1^2}
 \left[x+\frac{e}{s_2 A_1^2}(-\log(1-x)-x)\right].
\]
We sum this bound \textbf{after exponentiating within each bin}. Substituting an average fourth trace inside an exponential would not give the needed inequality.

\subsubsection{Reproducing the histograms}

The small public \texttt{HIST\_C} program in \texttt{verify.py} enumerates the bins exactly. The following symmetries give both a speedup and a counting proof.

\begin{enumerate}
\item Distinguish the position of magnitude $k'$. For $k'=1$ mark any of the five. Translate by a signed shift to put the distinguished position at 0 and globally negate if necessary to make it positive. Restore a factor $2\cdot256$, dividing by five for $k'=1$. This transformation preserves all squared correlations.
\item For each of the four remaining positions use an exponent in $1,\dots,255$ plus 256 for a negative sign, so that $X^{256}=-1$ encodes signs. Mark any one of minimum 2-adic valuation among the four positions. If there are $c$ such positions give this marked configuration weight $1/c$. Let $v$ be the corresponding power of two, one of $1,2,4,\ldots,128$.
\item There are $128/v$ choices for the marked position modulo 256. The substitution $X\mapsto X^u$ for odd $u$ permutes signed monomials and preserves the squared-correlation sum. Indeed it commutes with inversion of $X$ and permutes up to sign the coefficients of $w(X)w(X^{-1})$. Choosing an odd unit modulo 512 maps each fixed marked position to $v$ modulo 256, bijectively on all remaining choices and signs. Minimum valuation and $c$ are unchanged. Enumerate only the marked position $v$, then the other three in increasing order among the larger multiples of $v$. Enumerate all 16 remaining sign patterns. Weight each by $12(128/v)/c$, an integer since $c\in\{1,2,3,4\}$.
\item Each unordered pair contributes to one of the lags 1 through 127 unless antipodal, when its contributions cancel. For the signed exponent difference $t$ modulo 512 and $d=t\bmod256$, skip $d=128$. Add the magnitude product with sign $(-1)^{[t\ge256]+[d>128]}$ to lag $\min(d,256-d)$. Updating a lag from $r$ to $r+b$ adds $2b(2r+b)$ to $e$. This evaluates the displayed trace exactly.
\end{enumerate}

Let $H_{k',e}$ be the accumulated integers. Their sum at each $k'$ is $12\cdot16\binom{255}4$. The true number of signed placements in bin $e$ is
\[
 n_{k',e}=\frac{512 H_{k',e}}{12(1+4[k'=1])}.
\]
There are 24 nonempty bins with extrema 27 and 85 for the all-unit case, and 53 bins with extrema 66 and 196 for the doubled case. For example the counts before the final scaling at $e=45,108$ in the respective families are 26,481,086,400 and 26,454,156,576. The program regenerates the bins each run. As an independent check the exact bin mean must be $(4+(k')^2)^2+2(6+4(k')^2)254/255$. Cross terms from distinct unordered pairs average to zero by the independent signs, and each pair avoids the antipodal lag with probability $254/255$. All arithmetic is bounded by the pair count and the above total mass. No sampled statistic enters the certificate.

\subsection{Signed moments}

Fix an exact set of $h<18$ common vanishing factors of $y$ and a tilt $\lambda>0$. Conditional on $s,y$, integrate the rounding errors and $e_1$ using the direction bound with coefficients from $W^\top s$, then integrate $e$ with proxy $3/2$. This gives the quadratic exponentials with coefficients $\lambda^2(1+v/(1-h/128))$ on $\|W^\top s\|^2/2$ and $\lambda^2(3/2)$ on $\|Wy\|^2/2$, summed over the two polynomials. Integrating $e_2$ costs $\exp(\lambda^2s_2/2)$. Only now enlarge the exact-set indicator to the constraints $E_h$.

For a real vector $z$, $\exp(c\|Wz\|^2/2)=\mathbb E_g\exp(\sqrt c\,g^\top Wz)$ for a standard Gaussian $g$. This identity lets us apply the linear proxy for $s$ or the restricted proxy for $y$ before integrating $g$ by diagonalizing the symmetric matrix. Each polynomial contributes $\det(I-(3/2)cB')^{-1/2}$ or its transpose equivalent. The two polynomials square each factor, and $(19/100)^{4h}$ occurs once for the restricted vector. These Gaussians are only an integration identity in the proof. Put
\[
 x_1=\tfrac94(A_1\lambda)^2,\qquad
 x_2(h)=\tfrac32(1+v/(1-h/128))(A_1\lambda)^2 .
\]
The verifier checks both arguments are in $[0,1)$ at each use.

The choice $\lambda=3/(10A_1)$ gives the same scaled tilt $A_1\lambda=0.3$ in both families. Define
\[
 Z_{k'}=\sum_w\exp(\lambda(\langle w,D'_0\rangle-624A_1)),
 \qquad D_1=1,\quad D_2=16 .
\]
In this paragraph the symbols $D_1,D_2$ are multiplicities. Applying Markov to $\mathbf1_{h_0<18} Z_{k'}$, summing over exact zero sets and then using the enlarged events as above gives
\[
\begin{aligned}
 \Pr[h_0<18,\ Z_{k'}\ge D_{k'}]
 &\le \frac1{D_{k'}}\sum_e n_{k',e}\sum_{h=0}^{17}\binom{128}h(19/100)^{4h}\\
 &\qquad{}\cdot\exp\!\left(J_e(x_1)+J_e(x_2(h))+
             \lambda^2s_2/2-624A_1\lambda\right).
\end{aligned}\tag{1}
\]
The argument of every determinant is strictly below one. In particular $x_2(17)<0.83$. The exponent in (1) uses the actual $e$ for each signed placement. The tilt and cutoff are constant within each family.

\subsection{Why the two tests suffice}

Work outside the large-codimension event and both events in (1). Fix \textbf{any} input on the tape. The true cost at any position is bounded by the absolute value of the corresponding coordinate of $D'_0$. On any support we may choose signs agreeing with that vector. Hence five true costs cannot sum to at least $5\cdot624$, since one such term would give $Z_1\ge1$. There cannot be 16 distinct supports with one distinguished doubled weight achieving weighted sum at least $6\cdot624$, since this would give $Z_2\ge16$. Count distinct weighted supports, with one choice of signs per support.

The centers are at circular distance 1664. The opposite cost is at least $1664/2-208=624$ and the two costs sum to at least $1664-416=1248$. Write the true costs at the $f$ flips as $624+x_i$, in order of increasing rank. Then $0\le x_1\le\cdots\le x_f$. Every position earlier than flip $i$ has true cost at least $624-x_i$. Its opposite cost is at most $624+x_i$ and its true cost is at least its nearest cost. This also covers ties and earlier flips.

\begin{itemize}
\item Five flips already violate the unit test. If there are four flips, one preceding nonflip before the last would supply the fifth coordinate, with loss at most $x_4$. Hence $g_4=0$.
\item For three flips two distinct nonflips in increasing order preceding the second and third respectively would supply a unit violation, so $W(g_2,g_3)=0$. Give the third flip weight two and the others weight one. Any pair of preceding nonflips before the last supplies a doubled violation, since its loss is at most $2x_3$. Thus $\binom{g_3}2<16$.
\item For any $f\ge2$ we distinguish only the last two flips, with weights one and two respectively. Among the other positions we seek three unit witnesses in increasing order, the first before the penultimate flip and both others before the last. Their total loss is at most $x_{f-1}+2x_f$. The eligible prefix lengths after the exclusions are $a=r_{f-1}-1$ and $b=r_f-2$. Each of the $W(a,b,b)$ choices gives a different weighted support reaching the threshold. Earlier flips may serve as witnesses. Hence $W(a,b,b)<16$.
\end{itemize}

All public list rules follow on this one common event. No union bound over messages, rank patterns or witnesses is needed beyond the two signed sums. This proves the any-message inclusion bound required by the compressed-database simulation. Overflow is separate because it involves $U$.

\subsection{Exact enclosures}

The verifier uses integer and rational arithmetic for the probability calculation. For $-\log(1-x)$, recursively round each power up to a multiple of $2^{-96}$, sum the first 80 terms and bound the remainder by $x^{81}/(81(1-x))$ using the upward power. Round the result up on that grid. For \texttt{exp\_upper} with input $z$, use $u=|z|/1024<1/2$, $s=\sum_{j=0}^{21}u^j/j!$. Start from $s+2u^{22}/22!$ for nonnegative $z$, otherwise $1/s$. The positive series remainder is at most twice its first term. Square ten times rounding up to multiples of $2^{-512}$. These same rules check the Fourier estimates.

Round each (1) and the sum of the three fresh bounds up on the $2^{-512}$ grid. Round the collision bound up on the $2^{-2048}$ grid. The following decimals are individually rounded upward and are only for scale. The final calculation uses the unrounded rational enclosures.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Per-slot term & Upper bound in units of $2^{-137}$ \\
\midrule
At least 18 common factors & 0.001369659 \\
All-unit witness & 0.001388182 \\
Doubled witness, multiplicity 16 & 0.499214779 \\
Critical displacement $\omega$ & 0.000000022 \\
\bottomrule
\end{tabular}
\end{center}

Writing $f_i$ for just the sum of the first three enclosures with upward rounding, the integer checks give
\[
\begin{gathered}
 f_i<2^{-137},\qquad C_i<2^{-1097},\qquad
 \binom M2 C_i<2^{-586},\\
 2^{130}\left[\Lambda_{128}
       +128\left(f_i+\omega+\binom M2 C_i\right)\right]
 <\frac{501973}{10^6}=0.501973.
\end{gathered}
\]
All terms are nonnegative and the expression increases with committee size up to 128. Neither the 128-slot sum nor the joint witness estimate assumes independent decoding errors.

\section{Preparing the challenge and removing early programming}\label{sec:prepare}

The adversary may select its target after querying the tables. We therefore prepare a prospective challenge for each roster and account for what the adversary could have seen before selection. We use trace distance with the factor $1/2$ in front of the trace norm. Replacing channels step by step costs the sum of their distances on \textbf{reference prefix states} by contractivity on the remaining suffix. For XOR answers differing on query mass $p$, the cost is at most $2\sqrt p$. This follows by purifying the input and subtracting the two actions on the differing subspace. For a classical request the probability of a discrepancy suffices. We average these bounds with Cauchy--Schwarz. All table comparisons can use a common purification of the background rows, with deterministic overrides controlled by the classical history.

\textbf{Switch to the logical receiver.} The order of the changes matters here. We begin with the actual independent classical tables. The critical displacement event of Section~1 costs $S\omega$ on this distribution. We compare the real experiment with the endpoint through the prepared-response change on common good mass. The first-polynomial collision event belongs to the same exceptional mass and is charged once, as detailed below. On good mass all physical share XORs equal logical ones on the entire domain. All subsequent comparisons use the logical receiver. The hybrids need no assertion that a modified table would still pass the filter bound.

\subsection{Outer rows}

First regard all inner tables as sampled, with the true server keys known to the experiment. For each roster independently sample a prospective master $m$, independent uniform $r_i,K$, and the honest slot ciphertexts $c_i^*$ and keys $k_i$ on $r_i$. Sample uniform 96-byte triples $(p_i,u_i',y_i')$ and form $V^*,T^*$ as in Section~2. In independent backgrounds override
\[
 G(P,m)=(r_1,\ldots,r_N,K),\qquad
 H(P,V^*,i,k_i)=(p_i,u_i',y_i').
\]
This is exact lazy sampling from the start. The first address is independent of its replacement, and the distinct second addresses are chosen independently of their own new rows. Equivalently sample the full tables first and then independent masters. The classical choice of target after a prefix is allowed in either description.

The next experiment answers from the background outer functions before challenge and restores the programmed functions at challenge. The pre-challenge $G$ cost is $2g_0/\sqrt M$, where $g_0$ is the pre-challenge part of $g$. For $H$ and share calls fix the inner tables and keys. In the background prefix the prospective seed vector is still uniform and independent. For any proposed roster and body there is at most one vector giving that body with every slot map injective, by Theorem~1. Thus on good data the expected differing mass, including the indicator of goodness, is at most $M^{-N_*}$ at each position. Even a superposition specifies a roster on every basis input. The cost is at most $2v_0/M^{N_*/2}$ plus the probability of any noninjective slot. We will charge the latter and the original label exceptions together below.

Restoration at challenge includes all prospective outer rows, even those of non-targets. Both sides of the final comparison restore the non-target rows. This keeps consistency costs for non-targets in the pre-challenge charge, even if the adversary already saw their background rows.

\subsection{Inner labels}

The inner tables require more care: setup and encryption both draw tape labels. Outside a collision event, the following overrides give an equivalent way to sample the full prospective data.

\begin{enumerate}
\item We draw distinct $d_i$ and distinct $\rho_i$ in separate pools. All $2S$ strings $\sigma_i,\theta_i$ are distinct in one further pool. The fallback secrets $z_i$ are independent. We install $D_0(d_i,k)=(\rho_i,\sigma_i)$, independent uniform matrices at $\rho_i$ and independent full $B$ tapes at $\sigma_i,\theta_i$.
\item The setup tapes determine the slot keys. Distinct $\rho_i$ imply distinct $ek_i$, so we can draw distinct digests $h_i$ in a separate pool and install $h(ek_i)=h_i$.
\item The $r_i$ remain iid uniform. We sample independent uniform $k_i,\ell_i$ and install $U(r_i,h_i)=(k_i,\theta_i,\ell_i)$. The slot $c_i^*$ comes from $r_i$ and the tape at $\theta_i$, with the sampled check appended. Distinct digests give distinct $U$ addresses. All remaining addresses use independent backgrounds.
\end{enumerate}

The different pools need no cross-pool restrictions. Coupling independent sampling to sampling without replacement costs at most
\[
 \Lambda_S=(3\binom S2+\binom{2S}2)/M.
\]
The three size-$S$ pools are the $d_i,\rho_i,h_i$. The final pool covers both types of tape labels. Given distinct earlier inputs, each subsequent new value is fresh. In the outer comparison retain the indicators of distinctness and injectivity on the original good mass, dropping them only in upper bounds on nonnegative query weights. More explicitly, split at the probability of distinctness. The remaining mass costs at most $\Lambda_S$ in output probability distance. Conditional on distinctness the installed and background tape values together are independent uniform rows, independent of the matrices. Label sampling is without replacement, and $r_i$ are iid. The sufficient first-polynomial collision exception in this conditional distribution costs at most $\binom M2 C_\Sigma$ by Section~3. On the common good mass the original weights apply without normalization. This yields the pre-challenge costs even when selection is adaptive.

Next at every $c_i^*$ use the prepared $r_i,k_i$ directly, still requiring the appropriate $H$ check and enforcing the ordinary challenge exclusion. This change costs at most $\Delta$ on the common good part since all prospective inputs must occur in their lists except for this probability. To make the accounting explicit, the noninjectivity exception is charged \textbf{once across the outer and prepared-response changes}. Compare the two endpoints jointly on that exceptional classical mass using the trivial probability difference bound of one, and telescope changes only on the common good mass. The ledger reserves $2\Delta$, which also suffices if list inclusion is required in the pre-challenge comparison. The resulting endpoint has no remaining conditioning on decoding, critical displacement or injectivity. Equivalently, couple the initial independent draws with the distinct-label draws, discard the mismatch mass, and bound the endpoint difference trivially on the union of the other exceptional classical draws. On matching draws keep the original pre-challenge weights with indicators. This avoids assuming that conditioning on the absence of critical displacement preserves uniform rows.

\subsection{Filtering background coin seeds}

Denote the $2S$ installed $B$ addresses by $\mathcal L$. To prevent a background lookup from selecting an installed tape, we retain the $U$ overrides but temporarily restrict all background $U$ coin seeds to the complement of $\mathcal L$. We recover the unrestricted law by independently marking background addresses with probability $2S/M$ and replacing their seeds by uniform special seeds. Neither the key nor the check changes. The restricted prefix ignores the marks. All entries of the local list are determined by the secret, the slot and fixed arithmetic before any $U$ lookup. Thus at most $L_{\max}$ possible addresses per share can trigger a difference. Query superpositions cost at most
\[
 2q_U\sqrt{2S/M}+2s_q\sqrt{2S L_{\max}/M}.
\]
This union bounds the entire XOR answer. The logical search uses every trial and its choice of first full match is deterministic. For $c\ne c_i^*$ the candidate $r_i$ always fails its slot comparison. Every other candidate has a nonspecial tape address because $h_i$ is distinct from the other digests.

\section{Public simulation of all ordinary share calls}

A public simulator must do more than recognize an admissible slot: on success it must return the right input, even when the search starts with several candidates. We use Zhandry's compressed random oracle technique~\cite{zhandry} to separate an exact change of representation from the cost of reading the database directly.

\subsection{One row}

We purify the independent uniform \textbf{background} $B$ rows as uniform superpositions $|u\rangle$ of their values. After adjoining a blank symbol $|\perp\rangle$, we change basis on each row by
\[
 S_B=I-|w\rangle\langle w|,\qquad |w\rangle=|\perp\rangle-|u\rangle.
\]
It interchanges $|u\rangle,|\perp\rangle$ and fixes their joint orthogonal complement. In this representation every row starts blank. An external lookup away from the installed labels is $S_B O S_B$ on the addressed row, with $O$ the ordinary table-controlled XOR, acting trivially on the extra symbol. At installed labels use the override and leave the background alone. This is an exact representation of a uniform classical table observable through quantum lookups, since tracing out the original computational-basis table gives the classical mixture.

\subsection{\texorpdfstring{F\kern.015em rom}{From} a list check to diagonal access}

All malformed contexts and noncanonical requests have the fixed logical rejection answer throughout the comparisons, so restrict to canonical inputs. For $c\ne c_i^*$ fix the other tables, query and setup in the computational basis. The receiver uses at most $L_{\max}$ distinct nonspecial $B$ addresses, taking the union across the fixed schedule. The full logical share XOR, including re-encapsulation, the first-match rule, and the $H$ check, is diagonal as a control on these rows in the original basis. Extend its definition to blank symbols by declaring them nonmatching. The actual operation in compressed coordinates is this diagonal-control operation $O$ conjugated by the product of the swaps $S_B$ on its addresses.

For each one of these addresses, compare $O$ to $O_0$ treating the row as blank. The difference has norm at most two and is supported on values with the required first grouped $u$ polynomial, regardless of how many candidates use that same address. The projection of $w$ onto this set has norm at most $\sqrt{\gamma_i(A)}$. Since $O_0$ commutes with $S_B$, expanding the commutator of $O-O_0$ with $|w\rangle\langle w|$ bounds it by $4\sqrt{2\gamma_i(A)}$. Telescoping through the product of swaps gives a bound uniform over controlled blocks, even in superposition. We can now replace the true conjugated operation by $O$ acting directly in compressed coordinates. The total expected cost is at most $4\sqrt2\,s_q L_{\max} C_\Sigma^{1/4}$. Now only public $B$ calls change the compressed database.

\subsection{Removing the local secret}

For $c\ne c_i^*$ the simulator scans the nonblank entries in address order. At each row it computes the public $u$ and the unshifted $v$, compares the transmitted $u$ and subtracts the unshifted $v$ from the received midpoints to read off the nearest bits. With radius $\le208$ at most one message works for a given tape. The simulator repacks and tests all 665 base bytes for exact equality, \textbf{ignoring the three check bytes at this stage}. It rejects if no candidate works. For the first candidate $m'$ it makes \textbf{one} logical lookup $U(m',h_i)$. The returned check must equal the received $\ell$, and the addressed row must be present and itself give the encoded base on $m'$. Any mismatch forces rejection. Otherwise the simulator uses that key for the prescribed whole-body $H$ and tag test, returning $i\Vert m'$ only on success. For $c_i^*$ it uses the prepared pair with the body check as before.

Call a basis database good if every nonblank row puts every message in its local list at every indexed key, and no two different nonblank addresses have the same first grouped $u$ polynomial at any one indexed key. Installed addresses still have blank background. On a good database a matching base row is unique even before the check comparison, and so is the candidate it gives. This candidate occurs in the real list. A candidate equal to $r_i$ at another ciphertext cannot use the installed tape in the scan since its background is blank. If only the check of a prepared slot was altered then the prepared input fails full equality. Its installed label has no recorded row. A recorded success always supplies the matching row and the right $U$ address. Conversely a successful public scan gives a real listed candidate whose recorded check succeeds. No different earlier candidate can match. Thus the diagonal operations agree on the good subspace, including their positive seed outputs.

\subsection{Probability cost of a bad database}

Fix the keys and installed tapes. Let $\epsilon_B$ be the conditional probability a fresh row fails list inclusion for some indexed key and some message. Its expectation is at most $\Delta$. Fix all other database symbols while addressing one row. If the other rows are good, the fraction of values causing a bad database is at most
\[
 \epsilon'=\epsilon_B+q_B\sum_i\gamma_i(A_i).
\]
This uses at most $q_B$ other entries, since only external $B$ calls add entries. For each existing first grouped polynomial the new value matches with probability at most $\gamma_i(A_i)$. If the other rows are bad the addressed operation cannot restore goodness. This argument works \textbf{blockwise}, so the definition of a bad value may depend on the other entries. One can define goodness globally with the bound needed only on reachable input blocks at each call.

Let $\Pi$ project onto good databases. For a swap $S_B$, each off-diagonal block between good and bad has norm at most $\sqrt{2\epsilon'}$ by the rank-one expression, including blank on the good side. The intervening controlled answer preserves each subspace. Thus the corresponding off-diagonal norm for a public $B$ call is at most $\eta=2\sqrt{2\epsilon'}$. The bound also applies to an address superposition. Between such calls the real recorded circuit and the public scan preserve both subspaces and agree on the good part. Purify classical histories using extra registers.

After $j$ public calls the norm of either bad component is at most $j\eta$. For the incoming vector difference $\delta$ at the $j$th common public operation $X_j$, the good part obeys
\[
 \|\Pi X_j\delta\|\le\|\Pi\delta\|+2(j-1)\eta^2.
\]
Hence the final good difference has norm at most $q_B(q_B-1)\eta^2$. The output measurement ignores the database, so contributions add without good-bad cross terms. The change in probability on the good part is bounded by twice this norm and on the bad part by the larger squared norm, at most $q_B^2\eta^2$. Averaging and using $\mathbb E\gamma_i\le\sqrt{C_i}$ costs at most
\[
 8(3q_B^2-2q_B)(\Delta+q_B\Gamma).
\]

Finally restore unrestricted background $U$. The scan chooses its candidate before consulting $U$ and uses at most one logical input, so the mark argument costs $2(q_U+s_q)\sqrt{2S/M}$. This completes $D_{\rm sim}$ apart from the pre-challenge outer terms charged in $D_{\rm view}$. The scan is defined even on bad databases. It keeps the first-candidate rule throughout the remaining hybrids.

\section{Adaptive comparison}

\subsection{Private slices and activation}

To separate internal use of a slot key from an adversary query to it, we draw independent private random functions $I_i(V)$ of the same output type as $H$. In the simulated game each full background slice $(P,V,i,k_i)$ receives the row $I_i(V)$. This is distributionally exact since the indexed slices are disjoint and the background is uniform given all inner data. The prospective override at $V^*$ takes precedence after challenge.

The reference experiment has one classical active bit per slot, initially false. Corruption or a counted exact challenge response activates that slot; target selection activates every non-target slot. Activation is permanent. We call an inactive slot hidden. Both experiments have the same public matrices, digests and rosters.

\begin{itemize}
\item For a hidden slot the reference experiment omits the $D_0(d_i,k)$, $B(\sigma_i),B(\theta_i)$, $U(r_i,h_i)$ overrides and the $H$ slice at $k_i$. Independent backgrounds stand in for these values until activation, when the overrides take effect. The compressed background database is never reset. The scan considers all its entries without filtering any hidden labels.
\item Before challenge use background outer functions with this slice rule. At challenge supply the common prepared ciphertext and test string. Restore prospective outer programming for non-targets. Leave the chosen target master row detached permanently and restore prepared triples for active target slots, including later activations.
\item For $c\ne c_i^*$ use the public scan with current functions. For $c=c_i^*$ use the prepared pair and current check if active. \textbf{For a hidden slot at that ciphertext, reject every ordinary request}, including before the challenge and on other bodies. Enforce exact challenge exclusion first in both games. A counted command activates the slot and uses its prepared input. Corruption returns the full genuine key and generation coins.
\end{itemize}

Allowing even the private check to return a hidden input in the reference would require knowing it inside a stopped prefix. Instead charge the difference as follows. Before challenge, or for any other body, a hidden $I_i(V)$ has never been read by the reference on that history. The public slice is absent, and every previous ordinary query that would require this private row was rejected. The simulated check succeeds with probability $2^{-b}$ over its unused $y_i'$ bits for a fixed query, even for repeated attempts in the reference comparison. The expected differing weight is thus at most $\tau$. This costs at most $s_q\mathcal R(\tau)$. Adaptive activation later on does not affect the reference \textbf{prefix} comparison. On the target body after challenge the correct row is the prepared one and requires the second symmetry below.

\subsection{Conditional symmetries}

For a post-challenge history let $E_*$ be its active target indices. For $\Delta_m\in L$ set
\[
 J_{E_*}(z)=\Delta_m\prod_{i\in E_*}\left(\frac{z+i}{i}\right).
\]
The degree is at most $|E_*|<t$, with equality in the degree bound for $\Delta_m\ne0$. The zero shift gives the identity. Replace $m$ by $m+\Delta_m$ and each target $p_i$ by $p_i+J_{E_*}(i)$. By uniqueness the new sharing polynomial is $F+J_{E_*}$. Its corrections, the low interpolant, $T^*$, all exposed triples and the ciphertext are unchanged. This is a measure-preserving involution on the uniform inputs. The detached $G$ row is essential. At every earlier post-challenge prefix the active target set was a subset of the present one. Earlier pre-challenge operations use none of these prepared outer values. Hence on this classical history every previous operation, including all coherent calls and all operations on the compressed register, is unchanged. The unnormalized quantum state on the branch is preserved. This proves uniformity of $m$ relative to the reference prefix even under adaptive selection.

At any hidden target slot change the low $b-7$ bits determining $x_i$ by XOR with a fixed offset, obtaining $x_i'$. Replace $y_i$ by $y_i+T^*(x_i)+T^*(x_i')$ in $L_b$, leaving unused bits fixed. By interpolation uniqueness the tags do not change. The involution preserves the whole reference branch, so $x_i$ is still uniform in its block. On $V^*$ a canonical changed tag differs by a nonzero polynomial of degree at most $N-1+(256/b)(N-t+1)$. The expected weight for agreement at the hidden point is at most $\rho_*$. This gives the term $s_1\mathcal R(\rho_*)$. For a classical share input both this comparison and the unused-private-row comparison involve a definite success or rejection given the classical tables. They can be averaged as probabilities. For coherent inputs use the norm estimate.

Neither involution changes any $r_i$. All previously exposed inputs and every publicly recomputable value for those openings stay fixed. The test key $K$ is independent of all reference operations except the supplied test string. It is unused by the detached target $G$ and independent of all other rosters. Thus reference guessing probability is exactly $1/2$.

\subsection{Query costs and the only computational term}

Until a given slot activates, its $d_i,\sigma_i,\theta_i,k_i$ are unused by reference operations on that branch. In particular the public key uses the independently sampled setup tape and the slot ciphertext uses the independently sampled encryption tape and the independently sampled check. That check can be public while $k_i,\theta_i$ stay hidden. The values of the labels indexing those tapes have been detached. A hidden match on $c_i^*$ is rejected without reading its private function. The unrestricted background $U$ restored in Section~8 is independent of every special label. A changed $U$ lookup can affect any part of the answer, including its check. The comparison charges the entire address. Holding the other labels fixed and varying one hidden label over the available pool thus preserves the unnormalized branch state. This argument also applies to branches before target selection. On a branch where a slot has activated we no longer need to hide it.

\begin{itemize}
\item External $D_0,B$ inputs hit an inactive override with expected mass at most $S/(M-S+1)$ and $2S/(M-2S+1)$ respectively, by a union bound. A change between a background compressed lookup and a fixed override is supported only on the differing addresses, so the same norm comparison applies.
\item External $H$ inputs identify one roster and slot, and hit its hidden slice with mass at most $1/M$. On $c\ne c_i^*$ the scan's resulting key under the \textbf{reference} $U$ is also independent of the hidden $k_i$. This gives the same bound on an internal $H$ lookup. For $c=c_i^*$ the unused-row or changed-tag comparison already covers the response. Changing a $U$ answer and an $H$ answer in one share is bounded by first considering the possible $U$ difference and otherwise using the $H$ input computed with reference $U$. These are logical input differences of the entire diagonal response.
\item After challenge the only differing $G$ address is the target master, at mass at most $1/M$ by the first symmetry. With Section~7 this gives $2g/\sqrt M$. The remaining outer terms are exactly those in $D_{\rm view}$.
\end{itemize}

For precision about the remaining comparison, fix the classical setup and prospective draws, including installed matrices and tapes, challenge bit and test randomness, collectively $\lambda_0$. Leave the independent background functions, private $I_i$ and adversary randomness in the quantum experiment. They may be purified. At the $j$th of $L_q$ possible $U$ positions let $p_{ij}(\lambda_0)$ be the probability of an address $(r_i,h_i)$ \textbf{while $i$ is hidden}. We evaluate this probability on the reference prefix. At a share call the first candidate address is computed reversibly from the input and compressed database, with a dummy flag for paths using no lookup. This defines an ordinary projection even for a coherent superposition of ciphertexts. Let
\[
 P_i(\lambda_0)=L_q^{-1}\sum_j p_{ij}(\lambda_0).
\]
The $h_i$ are distinct. The sum of trace costs at these positions is bounded, conditionally, by $2\sum_j\sqrt{\sum_i p_{ij}}\le2L_q\sqrt{\sum_i P_i}$. For a whole share the matching-address subspace is diagonal in its input and the compressed database. The two answers agree outside the union of this subspace and the other disagreement cases just bounded. The same estimate therefore applies without a measurement by the real protocol.

We cap the total probability distance at one \textbf{before} averaging over $\lambda_0$. Since $\min(1,x+y)\le x+\min(1,y)$ for nonnegative costs, the only contribution still to bound is
\[
 D_U^{\rm need}=
 \mathbb E_{\lambda_0}\min\{1,2L_q\sqrt{\sum_i P_i(\lambda_0)}\}.
\]
For $L_q=0$ this is defined to be zero. The next section removes all $P_i$ from the final inequality.

\section{\texorpdfstring{F\kern.015em rom}{From} an address test to standard Module-LWE}\label{sec:decision}

\subsection{Stopping before opening}

Fix an indexed slot $i$. A reversible circuit $W_i$ chooses a uniform scheduled $U$ position, runs the reference prefix to its address, and computes a flag for equality with $(r_i,h_i)$ while $i$ is hidden. It assigns zero on dummy positions. It stops with zero \textbf{before} the first activation of $i$ if that would occur earlier. This includes corruption before challenge, selection of a different target, and a counted exact request for $i$. A history register preserves each classical command and a copy of its outcome, so different classical histories cannot interfere. Stopping is controlled padding to the end of the circuit. No registers are discarded in $W_i$.

The flag probability conditional on $\lambda_0$ is exactly $P_i(\lambda_0)$. For each choice of position all paths removed by stopping have zero contribution by monotonicity of activation. On the others the public simulation has identical operations. The circuit needs $r_i$ for its flag, public $ek_i,c_i^*$, and the public matrix. It needs neither the embedded secret vector nor the tape that made $c_i^*$. The following facts justify the simulation.

\begin{itemize}
\item The public scan uses only public encryption on its database. It never consults the special setup and challenge tapes for a hidden slot. For its prepared ciphertext the reference needs only equality testing and returns rejection. The background addresses behave as ordinary addresses in the reference.
\item The prospective challenge can be assembled with the supplied $c_i^*$, the other honest slot ciphertexts and independently sampled triples. The inner seed $r_i$ would be returned by restoration of a non-target $G$ row only \textbf{after} the stopped branch ends. For the selected target $G$ stays detached. The hidden $U$ override is absent.
\item Setup labels can be sampled without their tapes and $h(ek_i)$ programmed with its sampled digest. The missing setup state would first be required at corruption. Nobody else's opening contains it.
\end{itemize}

Unused draws in $\lambda_0$ therefore do not affect this conditional flag probability. All other slots, including those that can be opened, are generated normally. This is why a reduction for a \textbf{single} address can account for the entire adaptive process up to that address.

\subsection{\texorpdfstring{T\kern.05em wo}{Two} decision circuits}

Both distinguishers output the bit of the same flag test built from $W_i$. The first changes the public vector; the second removes the dependence of the ciphertext on the hidden input.

\begin{enumerate}
\item Given $(A,\mathbf t)$ with $k$ rows, install $A$ at the sampled public matrix label and encode $\mathbf t$ in $ek_i$. Convert to NTT for serialization. Sample uniform $r_i$ and generate $c_i^*$ by public PKE encryption with independent fresh CBD tape and an independent uniform three-byte check. Its opening will never be needed. This replaces the public vector by uniform with a cost equal to the first decision advantage.
\item Given $(D,b')$ with $k+1$ rows, interpret the top $k$ rows of $D$ as $A^\top$ and its last row as $\mathbf t^\top$. These are independent uniform blocks. Sample uniform $r_i$. Form $c_i^*$ by serializing the first $k$ entries of $b'$ as $u$ and its last entry \textbf{plus} the encoded bits of $r_i$ as $v$, with FIPS rounding followed by the chosen grouping, and append an independent uniform three-byte check. In the structured case $b'=Dy+(e_1,e_2)$, precisely the first hop's uniform-public-vector endpoint. In the uniform case even the uncompressed pair after adding the message is uniform independently of $r_i$. Deterministic packing preserves that independence, as does appending the check. There is no programmed $U$ lookup for this slot anywhere in the stopped reference prefix. Other slots always have different digests.
\end{enumerate}

The choice of matrices is by reversible relabeling or transposition of uniform ring entries. Unused matrix coordinates are independently filled. Neither decision circuit is given a random oracle or a decapsulation oracle by its Module-LWE challenger. Both sample or purify the needed environments themselves. This accounts for the two advantages per slot, even at rank 2 with unequal CBD parameters.

In the last distribution, before computing the flag, the entire stopped address state is independent of the uniform $r_i$. This includes trajectories ending in an early stop. Thus $\mathbb E P_i\le1/M$ there. The test may know $r_i$ when setting its flag. It does not give $r_i$ to the prefix. For a single forward test, summing the two decision bounds over slots and applying Jensen to Section~9 proves the first row of Section~5.

\textbf{One common decision experiment.} At a common rank, choose a uniform slot and a fair hop bit independently of the input. Convert one $(k+1,2,2)$ decision input to the selected parameters by Section~5. Output the chosen flag test with the same orientation in both hops. Write $a_i,b_i,c_i$ for its expected acceptance at the initial, intermediate and final distributions of slot $i$. The signed advantage of this mixed distinguisher is exactly
\[
 \frac1{2S}\sum_i[(a_i-b_i)+(b_i-c_i)]=
 \frac1{2S}\sum_i(a_i-c_i).
\]
Hence $\sum_i a_i\le\sum_i c_i+2S\mathrm{Adv}_{\rm MLWE}(\mathcal D)$ without guessing a sign or finding the best slot. In \textbf{every} row one may replace $E$ by this last $2S$ times absolute advantage. Here every slot has rank two.

\subsection{Explicit amplification}

We use the random iteration count of Boyer, Brassard, H{\o}yer and Tapp~\cite{search}. The following argument uses reversible access to the adversary circuit for the last two rows. It neither rewinds a live server nor assumes a second copy of an unknown quantum state. Hold $\lambda_0$ fixed. All remaining randomness, including the uniform position and the private random functions, starts from clean ancillas via $W_i$. Reflect about the flag and the prepared state using $W_i$, its inverse and a reflection about all-zero input. In the two-dimensional span of the normalized successful and unsuccessful projections, the initial coordinates are $(\sin\theta,\cos\theta)$ with $\sin^2\theta=p=P_i$. The two reflections rotate by $2\theta$ toward success. After $b$ iterations the success probability is $\sin^2((2b+1)\theta)$. We average over $b$ drawn uniformly from $0,\ldots,a-1$.

The resulting probability $F_a(p)$ satisfies
\[
 \tfrac14\min(1,a^2p)\le F_a(p)
 =\tfrac12-\frac{\sin(4a\theta)}{4a\sin(2\theta)}
 \le \min(1,(4a^2-1)p/3).
\]
The endpoints use continuity. The equality follows by summing cosines. For the upper bound use $|\sin(m\theta)|\le m|\sin\theta|$ and average the odd squares. If $a\sin(2\theta)\ge1$ the lower bound follows directly. Otherwise the nearer endpoint is at distance at most $\pi/(4a)$ by the chord bound on sine. Near zero each angle $(2b+1)\theta$ is at most $\pi/2$, so the same chord bound gives $F_a\ge(4/\pi^2)(4a^2-1)\theta^2/3\ge a^2p/4$. Near $\pi/2$ the sine in the numerator is nonpositive and $F_a\ge1/2$.

In the final uniform distribution $\mathbb E F_a(P_i)\le u(a)$. The two decision comparisons concern the \textbf{amplified test itself}, with amplification inside the distinguisher and expectation over the supplied instance outside. For $a=2L_q$ use
\[
 \min(1,4L_q^2\sum_i P_i)
 \le \sum_i\min(1,a^2P_i)\le4\sum_i F_a(P_i).
\]
Jensen gives the fixed-depth row. This step requires the conditional cap in Section~9. Amplifying a globally averaged success probability would not justify the same claim.

For the linear row draw $j$ with the stated weights $w_j$ and run the test for $a_j$. For a fixed instance put $x_i=\min(1,2L_q\sqrt{P_i})$. Whenever $x_i\ge2^{-J}$, take the least $j$ with $2^j x_i\ge1$. The total weight at this depth or greater is $2^{-j}\ge x_i/2$. At each such depth success is at least $1/4$, so the mixed test succeeds with probability at least $x_i/8$. For the remaining indices the Euclidean norm of their $x_i$ vector is at most $\sqrt S\,2^{-J}$. The capped expression in Section~9 is bounded by the norm of the whole $x_i$ vector, which in turn is at most this remainder plus the sum of the large coordinates. Average and apply the two decision comparisons to the mixed test. This proves the linear row.

Each test uses $2b+1$ calls to $W_i$ or its inverse. Its mean at fixed $a$ is $a$, and $\sum_j w_j a_j=L_q(J+2)$. The maximum is $2a-1$ at fixed $a$. These are calls \textbf{per decision algorithm}, each on one ordinary Module-LWE instance. The sum $E$ is a sum of separate decision advantages. A single decision experiment also suffices at a common rank.

\subsection{Implementation cost of a prefix}

We work in the usual finite quantum circuit model with a known preparation circuit for the adversary. In the one-run version the position can also be sampled classically. For amplification the reduction has the description and inverse of the purified prefix, including its initialization. We do not assume access to arbitrary unpreparable quantum advice.

A uniform table of bit strings can be simulated by the same blank-row construction as Section~8. For other finite alphabets use their uniform state in the swap. In a real execution of a lookup on a superposition each basis database gains at most one nonblank address. A sorted, padded list therefore suffices. The lookup reversibly extracts the addressed symbol or blank, applies the two swaps and controlled answer, then reinserts the resulting nonblank symbol. Insertion and removal use the canonical ordering and are inverse changes of coordinates with the address held fixed. The padding includes spare space for intermediate operations. A swap for a row of $b'$ bits is a reflection in $(|\perp\rangle-|u\rangle)/\sqrt2$, preparable with a flag bit and controlled Hadamards. Tables used only as controls may equivalently be kept in this compressed representation throughout, by conjugating all their uses by the basis change. The $B$ register is special because the public scan intentionally reads its compressed symbols. This read is reversible and diagonal. No measurement or list of classical adversary queries is assumed.

For an explicit size bound, $W_i$ needs at most $q_B$ stored background $B$ entries at prefix boundaries. A scan evaluates the public candidate routine on at most $q_B$ entries and checks one returned address. Including uncomputation this takes at most $2(q_B+1)$ candidate evaluations per share, plus table routing and the polynomial check. It uses at most two physical calls each to $U,H$ per such computation with a forward and reverse lookup, apart from separate private-slice routing. Matrix entries of all registered keys can be provided directly from the setup data. Each other compressed table needs at most its physical lookup count plus spare slots, including auxiliary XOF data. For amplification one may allocate even the total lookup count across all prefix invocations. This suffices also on superpositions traversing inverse circuits. Standard reversible padded scans have polynomial cost in list length and row size. More explicitly, a lookup in a list of capacity $Q'$ with address-plus-row bit length $b'$ can use $O((Q'+1)b')$ controlled bit operations for search, shifts and their cleanup, plus state preparation. The padding for the $B$ list in an inverse can also be limited by extending the forward prefix unitary arbitrarily on unreachable overflow states. The success reflection is diagonal on the flag and the reflection about zero preserves this finite circuit's amplitude-amplification analysis. These costs are part of the decision algorithms. The call counts above alone are not gate-count claims.

Exact finite uniform preparations and reflections specify the ideal circuit bounds. They have efficient arbitrary-precision implementations. For example a uniform state on a known interval can be prepared by binary splits with the rotation at each split given by the two subtree sizes. Non-power-of-two label pools can also use uniform indices and order-statistic selection among the unused labels. With a fixed universal gate set, approximating each entire decision test to output-probability error at most $\zeta$ in either distribution adds at most $2\zeta$ per decision advantage, hence $4S\zeta$ to $E$. It suffices to approximate each of $T$ constituent operations within operator norm $\zeta/T$ including their controlled inverses, by telescoping. This introduces no extra oracle assumption.

Combining the simulated-to-reference distance with the earlier simulation changes bounds the absolute change in guessing probability by $D_*+D_U$. The reference guessing probability is $1/2$. The factor of two in the theorem converts this difference to the advantage of Section~4.

\section{Straight-line circuit and exact counts}\label{sec:circuit}

\textbf{Theorem~3.} For every provisioned public shape $(t,N)$, the four online maps of Section~2 admit a straight-line circuit with the following exact counts. In particular a complete partial takes 6,020,850 word operations at 3-of-5 and at most 9,895,400 over all 8,128 pairs. They have no data-dependent control flow, memory addresses, counts of hash evaluations or shift distances. The sender and quorum identities are authenticated public inputs. The arithmetic counts depend only on $t,N$, even as these identities vary.

\subsection{Circuit model and verification}

The cost here is the work of the online protocol, not the cost of the decision circuits in the proof. We count unsigned 64-bit gates in the order
\[
  (\text{ADD or SUB},\ \text{MUL},\ \text{AND},\
   \text{XOR},\ \text{OR},\ \text{fixed shift}).
\]
Each gate call has unit cost. The mask count is every bitwise AND, including bit extraction and Keccak's nonlinear step. Mask creation by negation is a subtraction. There is no hidden compare, divide, sort, field operation or hash gate. Public constants, byte/word copies, zeroing, wiring, predetermined permutations, loop counters and instrumentation are free. After unrolling, each copy is just a reference to existing wires. Gate costs refer to this specified program before optimizations. There is no assertion that one gate equals one CPU instruction.

The same program body is type checked before its numerical execution. In \texttt{verify.py}, \texttt{cc -x c++ -std=c++11 -fsyntax-only} sees a \texttt{Wire} type for every data byte and word, including full ciphertexts, response bytes, keys and seeds. It can be initialized from public literals but has no conversion back to an integer, pointer or boolean, no arithmetic operators and no indexing operators. Each primitive returns another wire. Shifts require a public unsigned count. Memory copies and clears in this pass have data-wire destinations and public sizes. The only numeric arrays used to direct control or addressing are public, including the schedule, header and authenticated IDs. The type pass is an additional check of the displayed circuit discipline. It is not a formal timing analysis of generated native instructions.

The numerical pass uses the C99 gate bodies with unsigned wraparound. It records the count vector at the individual gates. \texttt{counts(t,n)} separately evaluates formulas using only public dimensions and the list. \texttt{measured} requires exact equality on each tested invocation, including the last-match and no-match cases. Multiple nested gate evaluations in one expression can be ordered left to right in a straight-line expansion. Their inputs are pure data and the counters are only summed.

\textbf{Arithmetic ranges.} For $a,b<2^{63}$, the high bit of $a-b$ is $[a<b]$. For any word $x$, the high bit of $x\mathbin{\rm OR}(-x)$ is $[x\ne0]$. XOR with 1 gives the zero bit. To select $b$ when $u=1$, compute $a\oplus((a\oplus b)\mathbin{\&}(-u))$. The comparison at an interval $[l,h)$ XORs $[x<l]$ with $[x<h]$. A canonicality check subtracts the fixed integer $474^{512}$ bytewise over all 569 bytes per slot, retaining the final borrow. Even a redundant representation takes the full path, with low digits in range and validity forced to zero.

Division by $d$ uses $\lfloor x\lceil2^e/d\rceil/2^e\rfloor$. The circuit uses $(d,e)=(3329,39)$ for $x<2^{26}$, $(474,38)$ for $x<474\cdot2^{20}$, and $(3,16)$ for $x<225$. In each range $xd<2^e$, so the excess before flooring is less than $1/d$, and the product fits in 64 bits. For modulus $2q$ first shift $x$ right once and then divide by $q$. The largest inverse butterfly product is below $2q^2$. The quadratic dot product reduces the factor involving $\gamma$ before the next multiplication, keeping each accumulated coefficient below $4q^2<2^{26}$. Compression takes at most $3328\cdot1024+1664$ after reduction. The receiver may add the message representative before reduction.

\textbf{Expanding $u$.} Zero-pad the 569 bytes into 228 little-endian 20-bit limbs. At digit $j$ the length required is at most $\lceil(4552-8j)/20\rceil$ limbs even on noncanonical inputs, since division by 474 removes more than eight bits of capacity. Long division by this public schedule takes exactly 64,410 limb steps. Each dividend is a remainder shifted left by 20 plus one limb and is below $474\cdot2^{20}$. Every extracted digit is in $[0,473]$. High unused digits of an invalid encoding are safely ignored after canonicality has been recorded.

For integers $0\le g\le474$ the consecutive 10-bit code boundaries have the formula
\[
 E(g)=2g+[g>189]+[g>318]+[g>361]
 +\left\lfloor\frac{2(g-363)_++2}{3}\right\rfloor-[g>426].
\]
With $P(a)=\lfloor(3329a+383)/1024\rfloor$, the doubled center of group $g<474$ is $P(E(g))+P(E(g+1))-3$. These are exact finite identities, checked against every boundary and center from the dynamic program. Positive part uses a mask. The eight $v$ centers use full scans. These formulas save most of the old expansion cost. The independent public encoder retains the simpler linear scan and full bytewise serialization.

For doubled-grid decryption, inverse-transform both key polynomials. Compute the centered lift as $((x+1664)\bmod q)-1664$. The schoolbook negacyclic product uses unsigned arithmetic for signed values modulo $2^{64}$. The magnitude of the true unreduced difference is bounded by $512\cdot1664\cdot\max UC+\max VC<2^{20}(2q)$, where $UC,VC$ are doubled cell centers. Adding $2^{20}(2q)$ therefore gives its true nonnegative offset below $2^{34}$ even if intermediate sums wrapped. Fold the upper part at bit 22 by the public constant $2^{22}\bmod 6658$. The result is below $2^{26}$, so the preceding quotient circuit applies. Rectangular fixed loops also cover noncanonical received slots. There is no secret parity branch.

\textbf{Remaining operations.} Bitonic stages have widths $2,4,\ldots,256$. Within each width the compare distances halve from half that width through one. Each comparison simultaneously exchanges the key and four limbs by masked XOR. Each bitonic merge orders one ascending and one descending half by first separating the lower and upper halves and then recursively merging those halves. This is the bitonic sorting network, with the original index encoded in the key to total-order ties. Both passes over $4\cdot831$ selected rank limbs use public indices. Every filter update visits all 23 destinations. Hit counts are operands to arithmetic gates only. CBD draws use fixed bit extractions and add/subtract pairs. All ring transforms have seven predetermined levels. SHA-3 and SHAKE use fixed input/output lengths and all 24 Keccak-f rounds. The domains of Section~5 are functions applied to wires, with no literal random-table indexing in the concrete circuit.

\subsection{Binary field and public prefix}

For a carryless $32\times32$ product, split each input into four masked words, one per bit position modulo four. Within any pair of classes the ordinary integer product has base-16 coefficients at most eight, hence no inter-coefficient carries. The parity of each coefficient gives the wanted bit. XOR products with equal output residue, mask once per residue with the appropriately shifted \texttt{0x1111111111111111} and XOR the results. The largest exponent is 62. Karatsuba on eight 32-bit limbs uses 27 such products. For $a=a_0+Xa_1,b=b_0+Xb_1$ with $X$ denoting a half-block shift, the cross term is $(a_0+a_1)(b_0+b_1)+a_0b_0+a_1b_1$. Work from the top 64-bit limb down, folding the top four limbs by $Z^{256}=1+Z^2+Z^5+Z^{10}$. The shifts into each adjacent limb are fixed. Inversion starts at $u=a$, performs $u\gets u^2a$ 254 times and then squares once. The result is $a^{2^{256}-2}$ at a cost of 509 multiplications. In Newton interpolation, before step $j$ the current polynomial fits the first $j$ points and the basis is $\prod_{i<j}(z+x_i)$. Divide the new residual by the basis at $x_j$, add the scaled basis to the polynomial and multiply the basis by $z+x_j$. All denominators are nonzero by disjoint point blocks or distinct authenticated identities.

At roster expansion \texttt{prepare} absorbs exactly \texttt{QK3A/H} and the serialized public roster, including the last partial rate block, with no padding yet. It saves all 25 lanes. For each call, \texttt{derive} copies those lanes, recomputes the public byte offset $(46+800N)\bmod136$ and absorbs the body, index and 32-byte key before the usual padding and squeeze. This is exactly the original function on the enlarged body. There is no secret or per-request work in this prefix. The fixed prefix is shared by all indices. Its one-time cost is 156,340 gates for 3-of-5 and 4,054,228 at size 128, in addition to public key expansion. Counting the prefix again for each 3-of-5 request would still give only 6,177,190 gates. The all-size online bound uses the provisioned state.

\subsection{Count formulas}

Each row is an exact vector of gates. \texttt{counts} sums the primitive formulas separately from the instrumented C run. The 3-of-5 totals are

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Operation & ADD/SUB & MUL & AND & XOR & OR & Shift & Total \\
\midrule
Encapsulate & 4,067,200 & 3,460,336 & 3,165,639 & 3,543,852 & 175,205 & 3,400,146 & 17,812,378 \\
\textbf{Partial} & 859,211 & 741,428 & 631,199 & 1,846,058 & 497,479 & 1,445,475 & \textbf{6,020,850} \\
Check one packet & 819,135 & 331,520 & 323,032 & 92,888 & 24,724 & 611,029 & 2,202,328 \\
Combine & 6,513,227 & 5,126,224 & 4,705,108 & 4,945,101 & 265,406 & 5,344,126 & 26,899,192 \\
\bottomrule
\end{tabular}
\end{center}

Combination includes $t$ public checks. The work limit concerns one complete server reply. It does not apply to the encapsulator, the sum over several servers or the combiner. The following constant parts of that reply exclude only canonicality, the outer hash, the tag and final masks.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Stage & ADD/SUB & MUL & AND & XOR & OR & Shift & Total \\
\midrule
Expand & 149,044 & 132,916 & 3,556 & 6,144 & 2,570 & 139,298 & 433,528 \\
Doubled residual & 142,848 & 143,360 & 256 & 0 & 0 & 5,376 & 291,840 \\
Rank & 12,032 & 512 & 23,808 & 70,656 & 256 & 6,400 & 113,664 \\
539 rows and scatter & 25,872 & 0 & 385,924 & 1,385,352 & 388,080 & 763,256 & 2,948,484 \\
One probe (repeat 23 times) & 21,378 & 18,816 & 8,158 & 12,487 & 3,480 & 19,895 & 84,214 \\
Recover & 31,488 & 28,416 & 10,672 & 15,708 & 4,432 & 28,104 & 118,820 \\
Confirm and mask & 541 & 0 & 676 & 8,449 & 3,935 & 1,996 & 15,597 \\
\bottomrule
\end{tabular}
\end{center}

Write $a,m,b,x,o,s$ for the six unit vectors in order. Let $Z=a+o+s+x$ be a zero test, $E(j)=j(o+x)+Z$ an equality test and $R=32(x+s)$ a field load. Per Keccak permutation and sponge with positive output define
\[
 P=24(101x+29(o+2s)+25b),\qquad
 S_r(i,j)=i(x+s)+2x+s+j(b+s)+(\lfloor i/r\rfloor+\lceil j/r\rceil)P.
\]
The first five parities copy the first row before adding 20 words, and rotation by zero is a wire. Each list row absorbs four input limbs, four digest limbs and a constant padding limb by wiring. Scatter costs $23(b+Z+x+a+4(x+b))+a$. The sweep is $R+4\cdot831x+539(P+Z+x+b+\mathsf{scatter})$. The 831 selections are made again in the rescan. One probe includes two forward transforms, one dot product, one inverse transform and three samplers. Each sampler at $\eta$ costs $S_{136}(33,64\eta)+256(2\eta(a+s+b)+a+2m+s)$. A forward transform has 896 butterflies of cost $m+2(a+2m+s)+3a$ and the inverse adds $256(m+a+2m+s)$. Each dot product costs $128(2(4a+5m+a+2m+s)+2(a+2m+s))$.

For the field let $F$ be multiplication and $B=F+4x$ multiply-add. From the split products and three Karatsuba levels,
\[
 F=16(s+b)+27(13b+16m+20x+s)+4(8+3\cdot4+9\cdot2)x+8(o+s)+4(7x+6s).
\]
It costs 1,602 gates. Let $z=2N-t+1$, $d=(46+800N)\bmod136$. For any threshold,
\[
\begin{aligned}
 C_0 &= N(569(2a+s)+b),\\
 H &= S_{136}(d+668N+33,96)-d(x+s)+3R+o+b,\\
 T &= z(R+B)+E(4),\\
 L &= \mathsf{rank}+\mathsf{sweep}+23\mathsf{probe}+\mathsf{recover}+\mathsf{confirm},\\
 \mathsf{Partial}&=C_0+\mathsf{expand}+\mathsf{residual}+L+2b+H+T+a+33b .
\end{aligned}
\]
Here $L$ totals 5,133,487. For 3-of-5 the variable parts $C_0,H,T$ cost 8,540, 140,047 and 13,372. At the maximum they cost 218,624, 3,392,023 and 425,862. The remaining 36 are fixed. \texttt{verify.py} takes the maximum over all 8,128 legal shapes and requires the exact vector on every instrumented partial invocation, including invalid bodies. The maximum vector is $(999185,848132,1084371,3579050,919839,2464823)$. All budgets are strict before any native optimization.

For the other circuits let $W=32(b+s)$ denote a field store, $h=N-t+1$, $c=668N+32z$, and $V=(813440,328064,304387,19633,5888,567534)$ the full public encoder. Interpolation on $r$ points costs $I(r)=r(2r+3)B+509rF$, by summing $4j+5$ multiply-adds and one inversion at step $j$. Then
\[
\begin{aligned}
 A_0&=R+I(t)+h(tB+4x)+N(zB+4x)+I(N)+zW,\\
 Q_0&=V+H+x+Z+2b+E(668)+T+R+a+(a+s)+4b+4x,\\
 \mathsf{Encaps}&=S_{136}(78+800N,32(N+1))+N(V+H)+A_0,\\
 \mathsf{Verify}&=C_0+b+Q_0,\\
 \mathsf{Combine}&=C_0+t(Q_0+b)+I(t)+W+\mathsf{Encaps}+b+E(c)+a+32b .
\end{aligned}
\]

\subsection{Complete server costs}
The following totals include every request-dependent hash, the canonicality check on all slots and the final mask. Only the public setup work is excluded. The largest value is attained at 2-of-128, leaving 104,600 operations below ten million.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Stage & 3-of-5 & 2-of-128 \\
\midrule
Canonicality of all slots & 8,540 & 218,624 \\
Local expansion & 433,528 & 433,528 \\
Doubled residual & 291,840 & 291,840 \\
Ranking & 113,664 & 113,664 \\
539 rows and masked scatter & 2,948,484 & 2,948,484 \\
23 first-polynomial probes & 1,936,922 & 1,936,922 \\
Second polynomial and message recovery & 118,820 & 118,820 \\
Membership, rehash and local mask & 15,597 & 15,597 \\
Whole-body hash & 140,047 & 3,392,023 \\
Tag check & 13,372 & 425,862 \\
Conjunctions and packet mask & 36 & 36 \\
\midrule
\textbf{Complete partial} & \textbf{6,020,850} & \textbf{9,895,400} \\
\bottomrule
\end{tabular}
\end{center}

\section{Reproduction and measurements}\label{sec:measure}
\subsection{Portable C99 contract}
The caller enforces the conditions under which the kernel implements the online circuit. Protocol literals require an ASCII-compatible execution character set. The caller supplies fixed-size, nonoverlapping buffers and checks framing and exact lengths, including the roster header and threshold bounds, before calling the kernel. Authenticate the roster and schedule, check each indexed key against its registered public key and digest, and require distinct registered public IDs in $[1,N]$ for combination. Check the return bits from \texttt{provision}, \texttt{unpack\_secret} and \texttt{verify}. Treat a malformed or missing delivery as the zero packet. In \texttt{combine}, distinguish the $t$ local flags and body canonicality from the final acceptance flag \texttt{flags[t+1]}; only the last authorizes use of the output key. The bare C functions do not enforce the caller's boundary.

The standalone program uses hosted ANSI C99 with eight-bit bytes and the exact unsigned types \texttt{uint8\_t}, \texttt{uint32\_t} and \texttt{uint64\_t}. It requires $\texttt{UINT\_MAX}\ge 2^{32}-1$, $2^{31}-1\le\texttt{INT\_MAX}<2^{64}-1$ and $\texttt{SIZE\_MAX}\ge 2^{32}-1$, with adequate address space, stack and object sizes for the roster, fixed buffers and scratch storage. These conditions preserve unsigned word arithmetic under integer promotion. In particular, the implementation does not target 16-bit \texttt{int}. Lengths and products for roster and ciphertext offsets use \texttt{size\_t}. The raw file interface requires binary-safe standard output.

The C expression for the squared modulus is \verb|((U)Q*(U)Q)| and the fold constant is \verb|((U)1<<22)|, where \texttt{U} denotes \texttt{uint64\_t}. Widening precedes multiplication and shifting. The remaining small native shifts use transform levels 0 through 6 or code widths 4 and 10. The word gates shift by public distances in $[0,63]$. The mutable polynomial pairs passed to \texttt{dot} and \texttt{coordinate} retain their array element types; the public matrix remains read-only. No conversion to a differently qualified nested array is required. These type and constant choices introduce no data gates.

\subsection{Offline checks}
Run the following commands in the distribution directory. The first needs Python 3.8 or later, its standard library, a writable temporary directory and a Unix compiler supporting C99 shared libraries and C++11 syntax checking. The standalone program needs neither Python nor a C++ runtime. Define \texttt{WIDE\_LIBRARY} to omit the driver.
\begin{verbatim}
python3 -I -B -W error verify.py
build=$(mktemp -d)
cc -std=c99 -O3 -Wall -Wextra -Werror -pedantic wide.c -o "$build/wide"
"$build/wide" wide.kat
"$build/wide" partial pk.bin dk.bin ct.bin > reply.bin
\end{verbatim}
The last command takes an unframed concatenation of fields in each of three files: the roster, one indexed secret key and the request. Invalid public framing or a roster mismatch gives a nonzero status. For a well-framed request the output is always 33 bytes; a noncanonical secret coefficient forces a masked zero packet. The caller authenticates the roster and sender and trusts locally generated keys. Provisioning and disk access precede the timed kernel. Applications can call \texttt{provision} and \texttt{unpack\_secret} once before using \texttt{partial}.

\paragraph{Independent vectors.}
The \texttt{wide.kat} file begins with \texttt{WIDE2} and a case count. For each of 2-of-2, 3-of-5 and 5-of-9, it supplies hex fields \texttt{HEADER}, \texttt{MASTER}, \texttt{PK}, one \texttt{DK} per identity, \texttt{CT}, \texttt{KEY}, one \texttt{REPLY} per identity and \texttt{BAD\_REPLY}. The negative test XORs 1 into the first tag byte at offset $668N$. All keys in this file are public test material.

The Python generator uses independent component arithmetic, a Keccak permutation checked against \texttt{hashlib} for the first 64 output bytes, Lagrange interpolation and Euclidean field inverses. The C implementation uses Newton interpolation and exponentiation. The default run compares both distributed files byte for byte with their regenerations before running the C vectors. The \verb|--emit| option deliberately rewrites the two files. For 3-of-5 the SHA-256 of the concatenated roster, all indexed keys, ciphertext, all positive packets and session key, in order, is
\begin{center}
\small\texttt{7250e0c2452c83c3fd20cee0ea0229b6077cd8ecf5e378dac6ae0e49f1ca4890}.
\end{center}

The embedded ACVP fixture~\cite{acvp} checks only the rank-two FIPS 203 component (group 1, case 1 in each of the key generation and encapsulation sets). It does not validate Wide. The suite checks the exact rational enclosures, trace histograms, field, transforms, raw file interface, all 539 forced matches under a rank permutation, and synthetic shortlist fill levels 0 through 24 and 539. For every one of the 8,128 pairs it evaluates the size and cost formulas and compares the six counters against an actual C partial on a noncanonical request. It separately exercises all servers in the seven committees of Section~\ref{sec:protocol}, including all ten 3-of-5 quorums, altered replies and a locally consistent global abort. The verifier evaluates the closed-form reduction bounds; it does not verify the security proof.

\paragraph{Compiler check.}
The optional command \verb|python3 -I -B verify.py --audit-ir| checks optimized LLVM intermediate code reachable from \texttt{partial}. For Apple Clang 16.0.0 on AArch64 it counted 15 functions, 201 branch sites, 1,000 memory sites and 523 shifts or rotations. The earlier uncached build reported 1,001 memory sites. The check marks data loads except direct rank-table and authenticated header loads, follows dependencies through loop back edges to a fixed point and checks branch, address, index, shift, division and call operands. It expects the tested numeric SSA dialect and can reject other compilers. It does not examine final instruction selection or prove constant execution time on any processor.

\subsection{Partial decapsulation latency}
We timed complete server replies, not individual probes. Both runs used an uninstrumented C99 shared library on Apple M4 Max (AArch64, Apple Clang 16.0.0, \texttt{-O3} and the flags above). Each entry is a median of nine batch means in milliseconds per complete reply, with 24 calls per batch after three warmups. The timed interval includes the Python \texttt{ctypes} call to \texttt{partial} on provisioned state. It excludes compilation, provisioning, key expansion, file I/O and transport. The harness checks the bytes after each batch. A dash means that the run did not report that case.

\begin{center}
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Build & Committee & Honest (ms) & Bad tag (ms) & All \texttt{ff} (ms) \\
\midrule
Register-cached & 3-of-5 & 0.8593 & 0.8620 & 0.8551 \\
Register-cached & 2-of-128 & 1.5704 & --- & --- \\
\midrule
Earlier uncached & 3-of-5 & 0.8697 & 0.8692 & 0.8745 \\
Earlier uncached & 2-of-128 & 1.5625 & 1.5542 & 1.5630 \\
\bottomrule
\end{tabular}
\end{center}

The earlier uncached run had honest 3-of-5 batch means of 0.8482 to 0.9032 ms. A separate Apple M4 run of the uncached implementation with Apple Clang 21.0.0 gave a 1.2164 ms median; repeated honest medians ranged from 0.9512 to 1.4903 ms. Only the 3-of-5 measurements on the M4 Max support the sub-millisecond description. They concern one partial reply, not a complete session or a deadline. Scheduling and processor frequency affect these measurements. No timing threshold enters the correctness test.

\paragraph{External timing measurements (\texttt{dudect} / Welch $t$-test).}
The five rows below are author-reported external measurements on Apple M4 Max, not reproduced by \texttt{verify.py}. The separate C99 harness and raw samples are not distributed. The register-cached run used five million samples, one million per row, excluding the earlier build and controls. The harness ran single-threaded on macOS~26.5.2 arm64 with Apple Clang~16.0.0 \texttt{-O3} and \texttt{mach\_absolute\_time()} at $41.67$~ns/tick. It randomized the class for each sample and copied inputs to the same buffer. The last two columns give the largest absolute Welch statistic across seven percentile crops from $50\%$ to $100\%$ and the second-order statistic on centered squares.

For zero versus 539 hits, the earlier uncached run gave $+123.28$~ns, untrimmed $t=+46.24$ and a cropped Welch $t$-statistic as high as $+279.13$. A separate $200{,}000$-sample run gave $-224.26$~ns and $t=-27.06$. The authors observed a stack reload in the earlier inner loop. Copying \texttt{bucket->hits} to a local variable before the 23 iterations of \texttt{scatter} kept the counter in a register in the inspected Apple Clang 16.0.0 AArch64 build. This observation neither establishes the cause of the shifts nor guarantees the same register allocation in other builds.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Experiment ($10^6$ samples each) & Diff. (ns) & Untrimmed $t$ & Max $|t|$ & 2nd-order $t$ \\
\midrule
\texttt{partial\_3of5\_honest\_vs\_mixed\_invalid} & $+99.52$ & $+0.65$ & $0.71$ & $+0.56$ \\
\texttt{gf256\_mul\_zero\_vs\_random} & $-0.10$ & $-0.77$ & $2.52$ & $-0.84$ \\
\texttt{shortlist\_scatter\_0hits\_vs\_539hits} & $+2.24$ & $+0.59$ & $2.36$ & $+0.70$ \\
\texttt{shortlist\_scatter\_1hit\_vs\_23hits} & $+5.23$ & $+0.87$ & $7.80^\dagger$ & $+1.20$ \\
\texttt{bitonic\_rank\_structured\_vs\_random} & $+1.87$ & $+0.34$ & $7.70^\ddagger$ & $+0.76$ \\
\bottomrule
\end{tabular}
\end{center}
\noindent Differences are untrimmed. For zero versus 539 hits, the $95\%$--$50\%$ crops gave $-0.24$ to $-0.43$~ns. Two other cropped maxima exceed the $|t|=4.5$ screening level, despite smaller untrimmed and second-order statistics.

\noindent $^\dagger$For one versus 23 hits, $99.9\%$ and $99.0\%$ gave $|t|=1.38$ and $2.16$. The $95\%$--$50\%$ crops gave $-1.42$ to $-3.03$~ns ($0.015\%$--$0.032\%$ of $9.4~\mu$s). Symmetric $500{,}000$-sample checks gave $+2.79$ and $-2.65$~ns. The one-hit versus one-hit control gave $+0.21$~ns and $t=+0.62$ at the $90\%$ crop.

\noindent $^\ddagger$For bitonic ranking, the $99.9\%$, $99.0\%$ and $50\%$ crops gave $|t|=0.84$, $1.49$ and $4.00$. The $95\%$--$75\%$ crops gave $-1.58$ to $-1.99$~ns ($0.016\%$--$0.020\%$ of $9.9~\mu$s). A separate million-sample build with an inline \texttt{volatile} mask gave $|t|\le1.02$. The controls do not supersede the two residuals.

\noindent A fixed operation count does not explain either cropped result. The timing tests serve as software regression checks on one processor and compiler. They do not certify constant-time execution in silicon or across compilers, or resistance to power or electromagnetic analysis.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\noindent The manuscript is licensed under Creative Commons Attribution 4.0 International (CC BY 4.0). The reference code and test vectors are licensed under MIT.


\begin{thebibliography}{99}
\small
\raggedright
\bibitem{original} Qian Peng and Peiwei Wu. \emph{Zero-Flooding One-Round Adaptive Threshold KEM at Modulus q=3329 with Tight QROM Security from Module-LWE}. Packed design, 2027-01-02. \href{https://github.com/zxcipo753/zero-flooding-one-round-q3329-threshold-kem-module-lwe/tree/d888976372b21cd60a2a3287c654583c8df5d65b}{\mbox{GitHub commit \texttt{d888976372b2}}}.
\bibitem{previous} Qian Peng and Peiwei Wu. \emph{Data-Oblivious Zero-Flooding One-Round q=3329 Threshold KEM for Arbitrary Thresholds from Module-LWE}. Exhaustive decoder, 2027-01-02. \href{https://github.com/zxcipo753/zero-flooding-one-round-q3329-threshold-kem-module-lwe/tree/512a40bab4c84f1f7936ce4d907ba96f83b28ba9}{\mbox{GitHub commit \texttt{512a40bab4c8}}}. See \texttt{patterns()} and \texttt{counts()} in \texttt{verify.py}.
\bibitem{v120} Qian Peng and Peiwei Wu. \emph{Sub-Millisecond Data-Oblivious Zero-Flooding One-Round q=3329 Threshold KEM for Arbitrary Thresholds from Module-LWE}. Uncached implementation, 2027-01-02. \href{https://github.com/zxcipo753/zero-flooding-one-round-q3329-threshold-kem-module-lwe/tree/3385f053948fba1e946b0e2ca65b7048feed2e9c}{\mbox{GitHub commit \texttt{3385f053948f}}}.
\bibitem{liu} Yijian Liu, Yu Zhang, Xianhui Lu, Yao Cheng and Yongjian Yin. \emph{How Compact Can NTRU Encryption Be? Heuristic Frontiers and Practical Schemes}. ASIACRYPT 2026. \eprint{2026/1715}, revised 2026-12-14, Appendix A.
\bibitem{lu} Tianpei Lu, Xinyuan Qian, Bingsheng Zhang, Cong Wang and Kui Ren. \emph{Certified List Decoding for Compact Lattice KEMs}. \eprint{2026/3502}, received 2026-12-21, approved 2026-12-22.
\bibitem{stehle} Damien Stehl\'e. \emph{ML-KEM's Failure Probability is Tiny, Provably}. \eprint{2026/3104}, approved 2026-12-01.
\bibitem{bkw} Chris Brzuska, Michael Kloo\ss{} and Ivy K. Y. Woo. \emph{Threshold Public-Key Encryption: Definitions, Relations, and CPA-to-CCA Transforms}. PKC 2026. \eprint{2025/1665}, revised 2026-07-17.
\bibitem{adamas} Shengli Liu, Shuai Han, Yunxin Zhang and Yunxiao Zhou. \emph{Adamas: One-Round Lattice-Based Threshold KEM and PKE under Adaptive Corruptions}. \href{https://csrc.nist.gov/csrc/media/Projects/threshold-cryptography/documents/TCall-1/Adamas-PW03.pdf}{\mbox{NIST Threshold Call, PW03}}, preview writeup 0.1, 2026-10-08, Section 2.3.
\bibitem{zhang} Yuxin Zhang, Yunxiao Zhou, Shuai Han, Shengli Liu and Xinyi Huang. \emph{Adaptively CCA-Secure Threshold Decryption from Lattices with Polynomial Modulus}. \eprint{2026/1627}, revised 2026-09-19.
\bibitem{pilvi} Valerio Cini, Russell W. F. Lai and Ivy K. Y. Woo. \emph{Pilvi: Lattice Threshold PKE with Small Decryption Shares and Improved Security}. ASIACRYPT 2025. \eprint{2025/1691}, revised 2026-01-07.
\bibitem{hwang} Yisol Hwang, Shuichi Katsumata, Seonhong Min, Guilhem Niot and Yongsoo Song. \emph{Proving Threshold Regev PKE from Adaptive Hint-MLWE: Efficient, Non-interactive, and CCA Secure}. \eprint{2026/1585}, revised 2026-10-13.
\bibitem{boudgoust} Katharina Boudgoust, Oleksandra Lapiha, Rafa\"el del Pino and Thomas Prest. \emph{IND-CCA Lattice Threshold KEM under 30 KiB}. PKC 2026. \eprint{2026/021}, revised 2026-09-22.
\bibitem{lapiha} Oleksandra Lapiha and Thomas Prest. \emph{A Lattice-Based IND-CCA Threshold KEM from the BCHK+ Transform}. ASIACRYPT 2025. \eprint{2025/1958}, revised 2025-11-28.
\bibitem{listen} Jiahao Xuan, Amin Sakzad, Ron Steinfeld and Muhammed F. Esgin. \emph{LiSTEn: Lattice-Based Silent Threshold Encryption from Programmable Secret Sharing}. \eprint{2026/3379}, approved 2026-12-20.
\bibitem{ta} The-Anh Ta, Dongxi Liu, Sid Chau and Jiafan Wang. \emph{Threshold Key Encapsulation Mechanisms via MPC: ML-KEM Compatibility and Optimization}. \eprint{2026/2220}, approved 2026-09-27.
\bibitem{airlock} Jipeng Zhang and Jiaheng Zhang. \emph{Airlock: Maliciously Secure Two-Party Decapsulation for Unmodified ML-KEM}. \eprint{2026/3563}, approved 2026-12-25.
\bibitem{holocron} Jihoon Cho, Siwoo Eum, Kyoohyung Han, Intak Hwang, Jaejun Ko, Jihoon Kwon, Byeonghak Lee, Sangyub Lee, Seonhong Min, Hwajeong Seo, Yongsoo Song and Hyojin Yoon. \emph{Holocron: Ciphertext-Interchangeable Threshold K-PKE via FHE}. Presented by Yongsoo Song, \href{https://csrc.nist.gov/Presentations/2026/tcpt3-1a3}{\mbox{NIST TCPT3, talk 1a3}}, 2026-09-30.
\bibitem{fips} National Institute of Standards and Technology. \emph{Module-Lattice-Based Key-Encapsulation Mechanism Standard}. FIPS 203, 2024-08-13. \href{https://doi.org/10.6028/NIST.FIPS.203}{\mbox{DOI: 10.6028/NIST.FIPS.203}}.
\bibitem{nist} Lu\'is T. A. N. Brand\~ao and Ren\'e Peralta. \emph{NIST First Call for Multi-Party Threshold Schemes}. \href{https://csrc.nist.gov/pubs/ir/8214/c/final}{\mbox{NIST IR 8214C}}, final, 2026-01-20. DOI: 10.6028/NIST.IR.8214C. Sections 7, 10.2 and 11.2, Requirements 11.1--11.2 and Appendix A.2.2.
\bibitem{zhandry} Mark Zhandry. \emph{How to Record Quantum Queries, and Applications to Quantum Indifferentiability}. Advances in Cryptology---CRYPTO 2019, LNCS 11693, pp.~239--268. Springer, 2019-08-01. \href{https://doi.org/10.1007/978-3-030-26951-7_9}{\mbox{DOI: 10.1007/978-3-030-26951-7\_9}}.
\bibitem{search} Michel Boyer, Gilles Brassard, Peter H{\o}yer and Alain Tapp. \emph{Tight bounds on quantum searching}. \href{https://arxiv.org/abs/quant-ph/9605034}{\mbox{arXiv:quant-ph/9605034}}, 1996-05-23, Lemma 2.
\bibitem{acvp} National Institute of Standards and Technology. \emph{ACVP-Server}: ML-KEM key generation and encapsulation/decapsulation, FIPS 203 test vectors. \href{https://github.com/usnistgov/ACVP-Server/tree/3adf0837732eab0f801b387692b2db2166687208/gen-val/json-files}{\texttt{gen-val/json-files}}, 2026-12-21, commit \texttt{3adf0837732eab0f801b387692b2db2166687208}.
\end{thebibliography}
\end{document}